\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{compatible-circuit-decompositions}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{compatible-circuit-decompositions}{Author block patch failed}{}}
\makeatother
\usepackage{array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}
\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}

\AtBeginDocument{%
}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{compatible-circuit-decompositions}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{compatible-circuit-decompositions}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{compatible-circuit-decompositions}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{compatible-circuit-decompositions}{Margin overlay patch failed}{}}
\makeatother

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\id}{\operatorname{id}}

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@DeV\endcsname{%
  Matt DeVos.
  \href{https://www.sfu.ca/~mdevos/papers/sbase.pdf}{\emph{Stable bases and circuit decompositions}}.
  Undated manuscript.}

\expandafter\def\csname paper@FZ00\endcsname{%
  Genghua Fan and Cun-Quan Zhang.
  \href{https://doi.org/10.1006/jctb.1999.1923}{\emph{Circuit decompositions of Eulerian graphs}}.
  J. Combin. Theory Ser. B \textbf{78}(1) (2000), 1--23.}

\expandafter\def\csname paper@Fle80\endcsname{%
  Herbert Fleischner.
  \href{https://doi.org/10.1016/0095-8956(80)90077-5}{\emph{Eulersche Linien und Kreis\"uberdeckungen, die vorgegebene Durchg\"ange in den Kanten vermeiden}}.
  J. Combin. Theory Ser. B \textbf{29}(2) (1980), 145--167.}

\expandafter\def\csname paper@FBZZ19\endcsname{%
  Herbert Fleischner, Behrooz Bagheri Gh., Cun-Quan Zhang and Zhang Zhang.
  \href{https://doi.org/10.1016/j.jctb.2018.11.008}{\emph{Cycle covers (III)---Compatible circuit decomposition and $K_5$-transition minor}}.
  J. Combin. Theory Ser. B \textbf{137} (2019), 25--54.}

\expandafter\def\csname paper@FGJ07\endcsname{%
  Herbert Fleischner, Fran\c{c}ois Genest and Bill Jackson.
  \href{https://doi.org/10.1002/jgt.20262}{\emph{Compatible circuit decompositions of 4-regular graphs}}.
  J. Graph Theory \textbf{56}(3) (2007), 227--240.}

\expandafter\def\csname paper@Jac93\endcsname{%
  Bill Jackson.
  \href{https://doi.org/10.1017/CBO9780511662089.008}{\emph{On circuit covers, circuit decompositions and Euler tours of graphs}}.
  In \emph{Surveys in Combinatorics, 1993}, London Math. Soc. Lecture Note Ser. \textbf{187}, Cambridge Univ. Press, 1993, 191--210.}

\expandafter\def\csname paper@NW61\endcsname{%
  C.~St.~J.~A. Nash-Williams.
  \href{https://doi.org/10.1112/jlms/s1-36.1.445}{\emph{Edge-disjoint spanning trees of finite graphs}}.
  J. London Math. Soc. \textbf{s1-36}(1) (1961), 445--450.}

\expandafter\def\csname paper@OAI26\endcsname{%
  OpenAI.
  \href{https://cdn.openai.com/pdf/04d1d1e4-bc75-476a-97cf-49055cd98d31/cdc_proof.pdf}{%
    \emph{A proof of the cycle double cover conjecture}}.
  2026.}

\expandafter\def\csname paper@Oum26\endcsname{%
  Sang-il Oum.
  \href{https://arxiv.org/abs/2607.16356}{%
    \emph{A proof of the cycle double cover conjecture by OpenAI: An exposition}}.
  Preprint arXiv:2607.16356v3 (2026).}

\expandafter\def\csname paper@Tut61\endcsname{%
  W.~T. Tutte.
  \href{https://doi.org/10.1112/jlms/s1-36.1.221}{\emph{On the problem of decomposing a graph into $n$ connected factors}}.
  J. London Math. Soc. \textbf{s1-36}(1) (1961), 221--230.}

\expandafter\def\csname paper@Uly26\endcsname{%
  N.~Ulyanov.
  \href{https://arxiv.org/abs/2607.13225}{\emph{Graph Puzzles III.1: A proof of Sabidussi's compatibility conjecture with 4 colours}}.
  arXiv:2607.13225 (2026).}

\expandafter\def\csname paper@Zha12\endcsname{%
  Cun-Quan Zhang.
  \href{https://doi.org/10.1017/CBO9780511863158}{\emph{Circuit Double Cover of Graphs}}.
  London Math. Soc. Lecture Note Ser. \textbf{399}, Cambridge Univ. Press, 2012.}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black,
  pdftitle={Graph Puzzles III.5-preview: Compatible circuit decompositions from 6 spanning trees},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  pdfsubject={Compatible circuit decompositions, Eulerian multigraphs, spanning trees},
  pdfkeywords={compatible circuit decomposition, transition system, Eulerian multigraph, spanning trees, exterior algebra, polynomial ring}
}

\title[Graph Puzzles III.5-preview: Compatible circuit decompositions]{Graph Puzzles III.5-preview: Compatible circuit decompositions from 6 spanning trees}
\author{Nikolay Ulyanov + AI-Slop}
\date{24 December 2026}

\begin{document}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par
\vspace{1.2em}

\begin{abstract}
\noindent\newthought{Abstract. }
Let $G$ be a finite loopless Eulerian multigraph with six pairwise edge-disjoint spanning trees, and prescribe at each vertex a set of pairwise disjoint pairs of incident edges. We prove that the edge set of $G$ can be partitioned into at most four even subgraphs so that the two edges of every prescribed pair lie in different parts. Decomposing each part into circuits gives a compatible circuit decomposition, that is, one in which no circuit contains both edges of a prescribed pair. In particular, for every circuit decomposition of $G$ there is a second one such that no two edges are consecutive in circuits of both. By the tree-packing theorem of Nash-Williams and Tutte, these conclusions hold for every loopless Eulerian multigraph that is $11$-edge-connected (equivalently $12$-edge-connected, since all its edge cuts are even). In the proof the four parts are regarded as colours, and simultaneous changes of the colours of edges are encoded by exterior products, which span chain complexes on the paths and cycles formed by the prescribed pairs. We bound the homology of these complexes, and the six trees turn the bounds into the exactness, in low degrees, of a complex over a polynomial ring. This exactness yields the partition.
\end{abstract}

\Needspace{7\baselineskip}
\section{Introduction}

We prove that if a finite loopless Eulerian multigraph has six pairwise edge-disjoint spanning trees, as every $11$-edge-connected one does, and a set of pairwise disjoint pairs of incident edges is prescribed at each vertex, then its edge set can be partitioned into circuits none of which contains both edges of a prescribed pair (\Cref{cor:12ec}).

A finite multigraph $G=(V(G),E(G))$ is \emph{Eulerian} if every vertex has even degree. Loops are excluded until \Cref{cor:loops}. A \emph{circuit} is a connected $2$-regular subgraph, and an \emph{even subgraph} of $G$ is a set $S\subseteq E(G)$ such that every vertex has even degree in the graph $(V(G),S)$. Every even subgraph is the union of pairwise edge-disjoint circuits. A \emph{circuit decomposition} of $G$ is a set of circuits whose edge sets partition $E(G)$.

Following Fleischner, Genest and Jackson \bothcite[-2.8cm]{FGJ07} and Fleischner, Bagheri Gh., Zhang and Zhang \bothcite{FBZZ19} we use the language of transitions. Let $E(v)$ be the set of edges incident with a vertex $v$. A \emph{transition} at $v$ is a set of two edges of $E(v)$. A \emph{partial $2$-transition system} $T$ on $G$ assigns to every vertex $v$ a set $T(v)$ of pairwise disjoint transitions at $v$, and $T$ is a \emph{$2$-transition system} if $T(v)$ is a partition of $E(v)$ for every $v$. A partition of $E(G)$ into even subgraphs is \emph{compatible} with $T$ if the two edges of every transition of $T$ lie in different parts, and a circuit decomposition is compatible with $T$ if none of its circuits contains both edges of a transition of $T$. Decomposing the parts of a compatible partition into circuits gives a compatible circuit decomposition. At every vertex of an Eulerian multigraph a partial system leaves an even number of edges unpaired. Pairing these edges arbitrarily extends $T$ to a $2$-transition system, and every decomposition compatible with the extension is compatible with $T$.

The \emph{transitions of a circuit decomposition} are the pairs of edges that are consecutive, at their common vertex, in one of its circuits; they form a $2$-transition system. Two circuit decompositions are \emph{mutually compatible} if they have no transition in common, that is, if each is compatible with the transitions of the other.

If the two edges of a transition of $T$ form an edge cut of $G$, then every circuit through one of them contains the other, and no circuit decomposition is compatible with $T$. Fleischner \bothcite{Fle80} proved that for planar Eulerian graphs this is the only obstruction, and Fan and Zhang \bothcite{FZ00} extended his theorem to Eulerian graphs without a $K_5$-minor. Fleischner, Bagheri Gh., Zhang and Zhang \citep{FBZZ19} gave a sufficient condition in terms of excluded transition minors. The complete graph $K_5$ has a circuit decomposition into two circuits of length five, and no circuit decomposition of $K_5$ is compatible with its transitions \citep[Section~2]{FGJ07}. When $T$ consists of the pairs of consecutive edges of an Euler tour of a graph of minimum degree at least four, a compatible circuit decomposition exists. This was conjectured by Sabidussi in 1975 \citep[Conjecture~1.2]{FGJ07}, and in \bothcite{Uly26} it is proved by means of a compatible partition into at most four even subgraphs.

For arbitrary transition systems the following conjecture is open. Fleischner, Genest and Jackson \citep[Section~2]{FGJ07} quote it as Conjecture~4.3 of the survey \bothcite{Jac93} of Jackson. DeVos \bothcite{DeV} states it as his Conjecture~1.4 for systems in which some edges may be unpaired, which is an equivalent formulation by the remark on partial systems above.

\begin{conjecture}[Jackson \citep{Jac93} and DeVos \citep{DeV}]\label{conj:6ec}
Every $2$-transition system on a finite $6$-edge-connected loopless Eulerian multigraph admits a compatible circuit decomposition.
\end{conjecture}

\Cref{conj:6ec} implies the cycle double cover theorem, which states that every bridgeless graph has a family of circuits covering each edge exactly twice. OpenAI \bothcite{OAI26} proved this theorem, and Oum \bothcite{Oum26} wrote an exposition of the proof. A proof of \Cref{conj:6ec} would give another proof, as follows. By Theorem~1.2.4 of Zhang's monograph \bothcite{Zha12} it is enough to find such a family of circuits for every simple $3$-connected cubic graph $H$. Let $2H$ be the Eulerian multigraph obtained from $H$ by replacing each edge by two parallel edges, and pair the two copies of each edge with each other at both of their ends. Then $2H$ is $6$-edge-connected. A circuit of $2H$ that contains at most one copy of each edge of $H$ corresponds to a circuit of $H$, so $H$ has a family of circuits covering each edge exactly twice if and only if this $2$-transition system on $2H$ has a compatible circuit decomposition \citep[Section~1]{FGJ07}, and \Cref{conj:6ec} asserts that it has one.

DeVos \citep[Theorem~1.5 and Corollary~1.6]{DeV} proved that every $2$-transition system on an $80$-edge-connected Eulerian graph has a compatible partition into at most six even subgraphs. In his Theorem~1.5 the transition system is replaced by an arbitrary simple graph of maximum degree at most~$2$ on the edge set, whose edges are the pairs to be separated. He also proved that $2^{10}$-edge-connectivity gives a compatible partition into at most three even subgraphs \citep[Theorem~1.7]{DeV}. His proofs apply a theorem on stable bases of matroids to families of edge-disjoint spanning trees, forty of them for the six-part theorem. Our main result needs six trees and gives four parts.

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:main}
Let $G=(V(G),E(G))$ be a finite loopless Eulerian multigraph with six pairwise edge-disjoint spanning trees, and let $T$ be a partial $2$-transition system on $G$. Then $E(G)$ can be partitioned into at most four even subgraphs so that the two edges of every transition of $T$ lie in different parts.
\end{theorem}

A $6$-edge-connected graph need not have six edge-disjoint spanning trees. For instance, $K_7$ is $6$-edge-connected and has $21$ edges, while six edge-disjoint spanning trees of $K_7$ would have $36$ edges. \Cref{conj:6ec} therefore remains open. Moreover, the conclusion of \Cref{thm:main} can fail for a $6$-edge-connected graph. The Petersen graph $P$ is cubic and has no proper $3$-edge-colouring, so no four even subgraphs of $P$ cover each of its edges exactly twice \citep[Theorem~1.3.2]{Zha12}. Hence, as DeVos remarks \citep[Section~1]{DeV}, the system of parallel pairs on the $6$-edge-connected multigraph $2P$ has no compatible partition into fewer than five even subgraphs.

By the theorem of Nash-Williams \bothcite{NW61} and Tutte \bothcite{Tut61} on edge-disjoint spanning trees, a graph has $k$ pairwise edge-disjoint spanning trees if and only if, for every partition of its vertex set into $s$ nonempty parts, at least $k(s-1)$ edges join different parts. In an Eulerian multigraph all edge cuts are even, so $11$-edge-connectivity implies $12$-edge-connectivity and gives this condition for $k=6$; the details are at the end of \Cref{sec:global}. The same theorem shows that six trees cannot be replaced by three in \Cref{thm:main}. Every nonempty proper subset of $V(P)$ is left by at least three edges of the Petersen graph $P$, and hence by at least six edges of $2P$. For every partition of the vertex set of $2P$ into $s\ge2$ nonempty parts, at least $6s/2=3s$ edges therefore join different parts. Hence $2P$ has three pairwise edge-disjoint spanning trees, while the conclusion of \Cref{thm:main} fails for it. We do not know whether four or five trees suffice.

\Needspace{3\baselineskip}
\begin{corollary}\label{cor:12ec}
Let $G$ be a finite loopless Eulerian multigraph with six pairwise edge-disjoint spanning trees (in particular, any finite loopless Eulerian multigraph that is $11$-edge-connected or, equivalently, $12$-edge-connected). Then every partial $2$-transition system on $G$ admits a compatible circuit decomposition. In particular, $G$ has a pair of mutually compatible circuit decompositions, and they are distinct if $G$ has an edge.
\end{corollary}

The transition system in \Cref{thm:main,cor:12ec} is arbitrary. Two parallel edges may be paired at both of their ends, and all three transitions of a triangle of $G$ may be prescribed. For comparison with the last assertion of \Cref{cor:12ec}, Fleischner, Hilton and Jackson conjectured that every $2$-connected Eulerian graph of minimum degree at least four has two mutually compatible circuit decompositions \citep[Conjecture~10.7.4]{Zha12}.

When loops are allowed, a loop has two incidences with its vertex and every other edge has one incidence with each of its ends. A transition at $v$ is then a pair of incidences at $v$ that belong to two distinct edges, and a partial $2$-transition system again prescribes pairwise disjoint transitions at each vertex.

\begin{corollary}\label{cor:loops}
Let $G$ be a finite Eulerian multigraph, possibly with loops, that has six pairwise edge-disjoint spanning trees (in particular, any $12$-edge-connected Eulerian multigraph), and let $T$ be a partial $2$-transition system on $G$ in the sense just described. Then $E(G)$ has a partition into at most four even subgraphs that is compatible with $T$, and $G$ has a circuit decomposition compatible with $T$.
\end{corollary}

We outline the proof of \Cref{thm:main}. The transitions of $T$ define a graph $\Gamma$ on the edge set of $G$, in which two edges are adjacent if they form a transition. Its components are paths and cycles, and a partition as in \Cref{thm:main} is a proper colouring of $\Gamma$ with four colours whose colour classes are even subgraphs of $G$. We start from a proper colouring and repair the degree parities by recolouring. Changing the colour of an edge $e$ from one colour of a pair $p$ to the other changes the parities by a vector that depends only on $e$ and $p$. These vectors lie in a space $Q$ of dimension $r$ over $\mathbb{F}_2$, after the triangles of $G$ all of whose transitions are prescribed have been factored out. In \Cref{sec:switches} we show that it suffices to find $r$ edges, each with a pair of colours, whose vectors form a basis of $Q$ and whose positions on each component of $\Gamma$ obey rules that make the $r$ colour changes independent of one another. We call such a choice a basis face.

The existence of a basis face is proved by homological algebra. The sets of edges with pairs of colours that obey the rules span a graded subspace $U$ of an exterior algebra, and the $r$ coordinates on $Q$ define commuting differentials $\partial_1,\dots,\partial_r$ on $U$. A basis face exists if and only if the composite $\partial_1\cdots\partial_r$ is nonzero, and this follows once the differential $\sum_kx_k\partial_k$ over the polynomial ring $\mathbb{F}_2[x_1,\dots,x_r]$ has, in its dual form, no cohomology below degree $r$. To prove this we substitute for the variables elements $a_1,\dots,a_r$ of an arbitrary field of characteristic~$2$. The complex then becomes a tensor product of complexes attached to the components of $\Gamma$. \Cref{sec:paths-even} bounds the lowest degree with nonzero homology for triangles, paths and even cycles, \Cref{sec:odd} does the same for odd cycles apart from one exceptional case, and \Cref{sec:small-odd} treats this case for the lengths five and seven. In \Cref{sec:global} the six trees enter. The edges of each tree already give vectors that span $Q$, and from this we deduce that the complex with $a_1,\dots,a_r$ substituted has no homology below the transcendence degree of $\mathbb{F}_2(a_1,\dots,a_r)$ over $\mathbb{F}_2$. An induction on the number of variables carries this vanishing over to the polynomial ring.

\section{Parity switches, allowed faces and triangle translations}\label{sec:switches}

From now on until the proof of \Cref{thm:main} in \Cref{sec:global}, $G=(V(G),E(G))$ is a finite loopless Eulerian multigraph with six pairwise edge-disjoint spanning trees $T_1,\dots,T_6$, and $T$ is a partial $2$-transition system on $G$. In this section we reduce \Cref{thm:main} to the existence of a basis of a vector space $Q$ over $\F$ that is made of vectors attached to edges of $G$ and obeys local rules (\Cref{prop:reduction}).

The \emph{conflict graph} $\Gamma$ is the simple graph with vertex set $E(G)$ in which two distinct edges $e$ and $f$ of $G$ are adjacent if $\{e,f\}\in T(v)$ for some vertex $v$. Two parallel edges that are paired at both of their ends give a single edge of $\Gamma$. An edge of $G$ lies in at most one transition at each of its two ends, so $\Gamma$ has maximum degree at most~$2$. Every component of $\Gamma$ is therefore a path, possibly with a single vertex, or a cycle of length at least~$3$. We call the vertices of $\Gamma$ \emph{positions}. A component of $\Gamma$ that is a $3$-cycle is a \emph{triangle component}, and its positions are \emph{triangular}. The following observation is also used by DeVos \citep[proof of Theorem~1.7]{DeV}.

\begin{lemma}\label{lem:triangles}
Three positions form a triangle component of $\Gamma$ if and only if they are the edges of a $3$-cycle of $G$ whose three transitions all belong to $T$.
\end{lemma}

\begin{proof}
Let $e_1,e_2,e_3$ be the positions of a triangle component. Each $e_i$ has degree~$2$ in $\Gamma$ and so lies in two transitions of $T$. These are transitions at the two different ends of $e_i$, because the transitions at one vertex are pairwise disjoint. Let $v_{12}$, $v_{23}$ and $v_{31}$ be the vertices at which $\{e_1,e_2\}$, $\{e_2,e_3\}$ and $\{e_3,e_1\}$ are transitions. Then $v_{12}$ and $v_{31}$ are the two ends of $e_1$ and hence distinct. By symmetry the three vertices are pairwise distinct, and $e_1,e_2,e_3$ are the edges of a $3$-cycle of $G$ on these vertices, with all three transitions in $T$. Conversely, the edges of such a $3$-cycle are pairwise adjacent in $\Gamma$, and they form a component because $\Gamma$ has maximum degree at most~$2$.
\end{proof}

We work over $\F$. Let
\[
  W=\Bigl\{z\in\F^{V(G)}:\sum_{v\in V(G)}z_v=0\Bigr\},\qquad
  D=\Bigl\{y\in\F^4:\sum_{c=1}^4 y_c=0\Bigr\}
\]
be the spaces of vectors with even coordinate sum; they have dimensions $|V(G)|-1$ and~$3$. For an edge $e$ with ends $v$ and $w$ let $b_e=\mathbf{e}_v+\mathbf{e}_w\in W$ be its incidence vector. The coordinates of $\F^4$ correspond to four colours $1,2,3,4$. A \emph{palette} is a set $p$ of two colours, identified with its indicator vector in $D$; we also write $ab$ for the palette $\{a,b\}$. The six palettes span $D$, and the complementary palette $p^\star=\{1,2,3,4\}\setminus p$ satisfies
\[
  p+p^\star=u=(1,1,1,1)\in D.
\]

For a colouring $c:E(G)\to\{1,2,3,4\}$ of the edges of $G$, the \emph{parity matrix} $M(c)\in\F^{V(G)\times\{1,2,3,4\}}$ has as its entry at $(v,\gamma)$ the parity of the number of edges of colour $\gamma$ incident with $v$. The colour classes of $c$ are even subgraphs if and only if $M(c)=0$. Every row of $M(c)$ sums to the parity of a degree of $G$, which is zero, and every column sums to twice the number of edges of one colour. Hence $M(c)\in W\otimes_{\F}D$. If an edge $e$ has a colour in a palette $p$ and receives the other colour of $p$ instead, then the \emph{switch column} $b_e\otimes p$ is added to $M(c)$.

Triangle components leave little room for recolouring, and we treat them by a separate device (\Cref{lem:tri-trans}), at the price of a quotient. Let $\mathcal{T}_\Gamma$ be the set of triangle components of $\Gamma$, and define
\[
  L=\spn_{\F}\{b_e\otimes u:e\text{ a triangular position}\}\subseteq W\otimes_{\F}D,\qquad
  Q=(W\otimes_{\F}D)/L.
\]
Put $r=\dim_{\F}Q$. For each of the spanning trees $T_t$ the vectors $b_e$ with $e\in E(T_t)$ form a basis of $W$. Since the palettes span $D$, the classes $b_e\otimes p+L$ with $e\in E(T_t)$ and $p$ a palette span $Q$. Apart from this property, the proof uses only that the six trees are pairwise edge-disjoint.

A set $I$ of positions, which we call \emph{selected}, splits into \emph{runs}, the vertex sets of the components of the subgraph of $\Gamma$ induced by $I$. The \emph{length} of a run is its number of positions. A run of length~$1$, $2$ or~$3$ is called a \emph{singleton}, a \emph{dimer} or a \emph{triple}.

\begin{definition}\label{def:face}
Let $I\subseteq E(G)$ be a set of selected positions and let $p_i$ be a palette for each $i\in I$. The set $\{(i,p_i):i\in I\}$ is an \emph{allowed face}, or simply a \emph{face}, if the following rules hold on every component $C$ of $\Gamma$.
\begin{enumerate}
  \item Any two adjacent selected positions carry complementary palettes $p,p^\star$.
  \item If $C$ is a triangle component, then at most one position of $C$ is selected.
  \item If $C$ is a path or an even cycle, then every run on $C$ has length~$1$ or~$2$. If $C$ is an even cycle, then in addition the selected positions of $C$ do not form the cyclic pattern $110110\cdots$, in which dimers and single unselected positions alternate around $C$.
  \item If $C$ is an odd cycle of length $n=2m+1\ge 5$, then at most $m+1$ positions of $C$ are selected, every run on $C$ has length $1$, $2$ or~$3$, and at most one run on $C$ is a triple. By rule~(i), a triple carries palettes $p,p^\star,p$.
\end{enumerate}
\end{definition}

Rules~(iii) and~(iv) serve two purposes. They exclude the configurations described in~\eqref{eq:no-chain} below, as the proof of \Cref{lem:basis-adjust} requires, and they keep enough faces for the homological bounds of \Cref{sec:paths-even,sec:odd,sec:small-odd}. The triple of rule~(iv) is used in the proofs of \Cref{lem:odd-rep,prop:len5}.

A \emph{one-position gap} of $I$ is an unselected position both of whose neighbours in $\Gamma$ are selected. If $i$ and $j$ are these neighbours, then some colour lies outside $p_i\cup p_j$ if and only if $p_j\ne p_i^\star$. We record a consequence of rules~(iii) and~(iv):
\begin{equation}\label{eq:no-chain}
  \parbox{0.86\linewidth}{in an allowed face, no cycle $C$ of $\Gamma$ is the union of runs of length at least~$2$ and of one-position gaps.}
\end{equation}
A triangle component carries no run of length at least~$2$, by rule~(ii). For an even cycle the configuration is the pattern excluded in rule~(iii). Let $C$ be an odd cycle of length $n=2m+1\ge5$ that is the union of $a$ dimers, $b\le1$ triples and one-position gaps. Then $n=3a+4b$ and $|I\cap V(C)|=2a+3b$. Since $n$ is odd and at least~$5$, we have $a\ge3$ if $b=0$ and $a\ge1$ if $b=1$. In both cases $2a+3b>(3a+4b+1)/2=m+1$, against rule~(iv).

An allowed face $\{(i,p_i):i\in I\}$ is a \emph{basis face} if the family $(b_i\otimes p_i+L)_{i\in I}$ of the classes of its switch columns is a basis of $Q$. In particular $|I|=r$.

\begin{lemma}\label{lem:basis-adjust}
For every basis face $\{(i,p_i):i\in I\}$ there is a basis face $\{(i,p'_i):i\in I\}$ with the same set of selected positions such that $p'_j\ne (p'_i)^\star$ whenever $i,j\in I$ are the two neighbours of a one-position gap.
\end{lemma}

\begin{proof}
We change the palettes one run at a time, first on the dimers and then on the singletons, and we leave the triples as they are. The set $I$ is never changed and adjacent selected positions keep complementary palettes, so we always have an allowed face. Whether it is a basis face is decided by the determinant of the $r$ classes $b_i\otimes p_i+L$ in a fixed basis of $Q$, which must be~$1$.

The treatment of the dimers rests on the identity
\begin{equation}\label{eq:dimer-sum}
  \sum_{p}p\otimes p^\star=0 \qquad\text{in }D\otimes_{\F}D,
\end{equation}
where the sum runs over all six palettes $p$. Indeed, a complementary pair $\{p,p^\star\}$ contributes
\[
  p\otimes p^\star+p^\star\otimes p
  =p\otimes(p+u)+(p+u)\otimes p
  =p\otimes u+u\otimes p.
\]
The palettes $12,13,14$ represent the three complementary pairs, and $12+13+14=u$. Summing over the three pairs therefore gives $u\otimes u+u\otimes u=0$.

\emph{Dimers.} Let $H_{\mathrm{dim}}$ be the graph whose vertices are the dimers of $I$, with one edge for each one-position gap that has its two neighbours in different dimers. Each end of a dimer is next to at most one such gap, so $H_{\mathrm{dim}}$ has maximum degree at most~$2$. A cycle of $H_{\mathrm{dim}}$, or a pair of parallel edges, would be a cycle of $\Gamma$ that is the union of dimers and one-position gaps, contrary to~\eqref{eq:no-chain}. Hence every component of $H_{\mathrm{dim}}$ is a path $R$ of dimers. Suppose that the dimers of $R$ lie on an odd cycle $C$ that carries a triple. The first and the last dimer of $R$ each have one end that leads to no further dimer of $R$, or $R$ is a single dimer with two such ends. By~\eqref{eq:no-chain}, at most one of these two ends is separated from the triple by a one-position gap, since otherwise $C$ would be the union of the dimers of $R$, the triple and one-position gaps.

We process the dimers of each path $R$ in their order along $R$, starting from the dimer that has a one-position gap between itself and a triple, if there is one. When a dimer $\{i,j\}$ is processed, at most one one-position gap lies between it and a triple or a dimer processed earlier. If there is such a gap, say between $i$ and a position $h$, we must achieve $p_i\ne p_h^\star$, and this forbids exactly one of the six ordered pairs $(p,p^\star)$ of palettes for $(i,j)$. With the columns at all other positions fixed, the determinant is bilinear in the columns at $i$ and $j$, hence a linear function of $p\otimes p^\star\in D\otimes_{\F}D$ as $(p,p^\star)$ varies. By~\eqref{eq:dimer-sum} its six values have sum~$0$. One of them, the present one, is~$1$, so at least two are~$1$, and at least one of these belongs to a pair that is not forbidden. We give $(i,j)$ such a pair of palettes.

\emph{Singletons.} We now process the singletons in any order. A singleton $i$ is next to at most two one-position gaps, and each of them forbids one palette at $i$, the complement of the palette at its other neighbour. So at least four palettes are permitted at $i$. Regard the palettes as the edges of the complete graph on the four colours. A set of palettes spans $D$ whenever its edges form a connected spanning subgraph, and this is the case for any four palettes, since the complete graph on four vertices remains connected when two edges are deleted. With all other columns fixed, the determinant is a linear function of the palette at $i$ that is nonzero at the present palette. It is therefore nonzero at one of the permitted palettes, which we give to $i$.

After these steps the required inequality holds at every one-position gap. For a gap between two dimers, or between a dimer and a triple, it was arranged when the later of the two runs was processed, and the palettes of these runs were not changed afterwards. For a gap next to a singleton it was arranged when the last singleton next to the gap was processed. There are no other one-position gaps. Indeed, the two neighbours of a gap lie in different runs, because a run and a single unselected position never make up a whole cycle of $\Gamma$, by the bounds on the runs in rules~(ii), (iii) and~(iv), and a cycle of $\Gamma$ carries at most one triple.
\end{proof}

In the next lemma the four colours are identified with the elements of the group $\F^2$.

\begin{lemma}\label{lem:tri-trans}
Let $c:E(G)\to\F^2$ be a proper $4$-colouring of $\Gamma$, let $\Delta\in\mathcal{T}_\Gamma$ be a triangle component of $\Gamma$, and put $L_\Delta=\spn_{\F}\{b_e\otimes u:e\in V(\Delta)\}\subseteq L$. For every $w\in L_\Delta$ there exists $t\in\F^2$ such that the colouring $c'$ with $c'(e)=c(e)+t$ for $e\in V(\Delta)$ and $c'(e)=c(e)$ for all other edges is a proper colouring of $\Gamma$ and satisfies $M(c')=M(c)+w$.
\end{lemma}

\begin{proof}
By \Cref{lem:triangles}, the positions of $\Delta$ are the edges $e_1,e_2,e_3$ of a $3$-cycle of $G$ with vertices $v_1,v_2,v_3$, where $e_k$ is the edge opposite $v_k$. Their colours are pairwise distinct. Since $\Delta$ is a component of $\Gamma$, the colouring $c'$ is proper for every $t$.

Let $a_k$ and $a_k'$ be the colours of the two edges of $\Delta$ at $v_k$. The set $\{a_k+t,a_k'+t\}$ equals $\{a_k,a_k'\}$ if $t\in\{0,a_k+a_k'\}$, and it is the complement $\F^2\setminus\{a_k,a_k'\}$ otherwise. In the first case the row of $M(c)$ at $v_k$ does not change, and in the second case $u$ is added to it. All other rows are unchanged. The sums $a_1+a_1'$, $a_2+a_2'$, $a_3+a_3'$ are the three nonzero elements of $\F^2$, because the three colours on $\Delta$ are distinct. Hence the translation by $t=a_k+a_k'$ adds $u$ to the rows of the two ends of $e_k$, that is, it adds $b_{e_k}\otimes u$ to $M(c)$. Since $b_{e_1}+b_{e_2}+b_{e_3}=0$, the space $L_\Delta$ consists of $0$ and the three vectors $b_{e_k}\otimes u$, and the lemma follows.
\end{proof}

\begin{proposition}\label{prop:reduction}
If $Q$ has a basis face, then the conclusion of \Cref{thm:main} holds for $G$ and $T$.
\end{proposition}

\begin{proof}
By \Cref{lem:basis-adjust} there is a basis face $\{(i,p_i):i\in I\}$ such that $p_j\ne p_i^\star$ whenever $i$ and $j$ are the neighbours of a one-position gap. We first construct a proper $4$-colouring $c$ of $\Gamma$ such that $c(i)\in p_i$ for every $i\in I$, and $c(g)\notin p_i$ whenever an unselected position $g$ is adjacent in $\Gamma$ to a position $i\in I$. For such a colouring, switching any set of selected positions to the other colours of their palettes gives again a proper colouring of $\Gamma$, because adjacent selected positions carry disjoint palettes.

Give each selected position $i$ a colour of $p_i$. The unselected positions are coloured on each component $C$ of $\Gamma$ separately. If $C$ contains no selected position, we colour it properly with four colours. If $C$ is a triangle component with a selected position $i$, we give its other two positions the two colours of $p_i^\star$. Otherwise $C$ has a selected position and is either a path or a cycle of length at least~$4$. The unselected positions of $C$ form maximal paths of consecutive unselected positions. Let $g_1,\dots,g_t$ be the positions of one of these paths, in their order along $C$. Suppose first that $t=1$. If $g_1$ has two selected neighbours $i$ and $j$, it is a one-position gap, and we give it a colour outside $p_i\cup p_j$, which exists since $p_j\ne p_i^\star$. Otherwise $g_1$ is an end of the path $C$ with a selected neighbour $i$, and we give it a colour of $p_i^\star$. Now let $t\ge2$. Each of $g_1$ and $g_t$ has at most one selected neighbour, so at least two colours are permitted for it, and all four colours are permitted for $g_2,\dots,g_{t-1}$. Give $g_1$ any permitted colour. At each subsequent position choose a permitted colour different from that of its predecessor. Even at $g_t$ at least two colours are permitted, and at most one of them is used by $g_{t-1}$.

The family $(b_i\otimes p_i+L)_{i\in I}$ is a basis of $Q=(W\otimes_{\F}D)/L$, and $M(c)\in W\otimes_{\F}D$. Hence there is a set $J\subseteq I$ with $M(c)+\sum_{i\in J}b_i\otimes p_i\in L$. Switching the colours of the positions in $J$ within their palettes gives a proper colouring $c'$ of $\Gamma$ with $M(c')\in L$. Since $L=\sum_{\Delta\in\mathcal{T}_\Gamma}L_\Delta$, we can write $M(c')=\sum_{\Delta\in\mathcal{T}_\Gamma}w_\Delta$ with $w_\Delta\in L_\Delta$. Apply \Cref{lem:tri-trans} to the triangle components one after another, with $w=w_\Delta$ and with the colours identified with the elements of $\F^2$. The triangle components are pairwise disjoint, so the result is a proper colouring $c''$ of $\Gamma$ with $M(c'')=M(c')+\sum_{\Delta}w_\Delta=0$. Its four colour classes are even subgraphs of $G$, and the two edges of every transition of $T$ are adjacent in $\Gamma$ and lie in different classes.
\end{proof}

\section{Local chain complexes, paths and even cycles}\label{sec:paths-even}

Let $F$ be a field of characteristic~$2$. In this section and the next two we attach to each component $C$ of $\Gamma$, equipped with linear functionals on copies of $D\otimes_{\F}F$, a chain complex over $F$ spanned by the allowed faces on $C$, and we bound from below the lowest degree in which this complex has homology. The field and the functionals are arbitrary here; the ones needed for \Cref{thm:main} are chosen in \Cref{sec:global}.

For each position $i\in E(G)$ let $D_i$ be a copy of $D_F=D\otimes_{\F}F\cong F^3$. The palettes are vectors of $D_i$. From now on $e_1=14$, $e_2=24$ and $e_3=34$ denote the palettes that contain the colour~$4$; they form a basis of $D$ and of $D_F$. Let $C$ be a component of $\Gamma$, and consider the exterior algebra $\bigwedge^\bullet\bigl(\bigoplus_{i\in V(C)}D_i\bigr)$ over $F$. In characteristic~$2$ its product is commutative, and $x\wedge x=0$. The \emph{local chain space} $\mathcal{C}_C$ is the graded subspace spanned by the wedges $\bigwedge_{i\in I}p_i$ of all allowed faces $\{(i,p_i):i\in I\}$ with $I\subseteq V(C)$, where the empty face gives~$1$ in degree~$0$. The part of the exterior algebra that has degree at most one in each $D_i$ is the direct sum of the spaces $\bigotimes_{i\in I}D_i$ over the subsets $I\subseteq V(C)$. The space $\mathcal{C}_C$ lies in this part and is the direct sum of its intersections with these spaces. The palettes on different runs of $I$ can be chosen independently. For a set $I$ that carries an allowed face, the intersection is therefore the tensor product of one factor for each run of $I$: a singleton $\{i\}$ contributes $D_i$, a dimer $\{i,j\}$ contributes
\[
  B_{ij}=\spn_F\{p\otimes p^\star:p\text{ a palette}\}\subseteq D_i\otimes_F D_j,
\]
and a triple $\{i,j,k\}$ contributes
\[
  B_{ijk}=\spn_F\{p\otimes p^\star\otimes p:p\text{ a palette}\}\subseteq D_i\otimes_F D_j\otimes_F D_k.
\]
We have $\dim_F B_{ij}=5$ and $\dim_F B_{ijk}=6$. To see this, use the basis $e_1,e_2,e_3$ of $D$, for which $e_a^\star=e_b+e_c$ when $\{a,b,c\}=\{1,2,3\}$. In a linear relation with coefficients $s_a$ on $e_a\otimes e_a^\star$ and $t_a$ on $e_a^\star\otimes e_a$, the coordinate at $e_a\otimes e_b$ gives $s_a+t_b=0$ for all $a\ne b$. So all six coefficients agree, and~\eqref{eq:dimer-sum} is the only relation. In a relation among the generators of $B_{ijk}$, the coordinate at $e_b\otimes e_a\otimes e_c$ with $a,b,c$ distinct is the coefficient of $e_a^\star\otimes e_a\otimes e_a^\star$, which is therefore zero, and the remaining generators $e_a\otimes e_a^\star\otimes e_a$ are independent because their first factors are.

Let linear functionals $\chi_i\in D_i^\vee=\Hom_F(D_i,F)$ be given for $i\in V(C)$. The \emph{contraction differential} $\partial$ on $\mathcal{C}_C$ has degree~$-1$ and deletes each factor in turn, with the value of its functional as coefficient:
\[
  \partial\Bigl(\bigwedge_{t=1}^k v_{i_t}\Bigr)
  =\sum_{t=1}^k \chi_{i_t}(v_{i_t})\bigwedge_{s\ne t}v_{i_s}.
\]
This is the restriction to $\mathcal{C}_C$ of the contraction of the exterior algebra with the functional $\bigoplus_i\chi_i$. We have $\partial^2=0$ because $\operatorname{char}(F)=2$. Every subset of an allowed face is an allowed face: deleting positions shortens runs, and an allowed face on an even cycle cannot properly contain the pattern excluded in rule~(iii), since one more selected position would create a run of length at least~$5$. Hence $\partial(\mathcal{C}_C)\subseteq\mathcal{C}_C$, and we call $(\mathcal{C}_C,\partial)$ the \emph{local complex} of $C$.

Our bounds are stated in terms of weights. At a non-triangular position $i$ the \emph{weight} is
\begin{equation}\label{eq:weight}
  w_i=3-\rk_F\{p\in D\text{ a palette}:\chi_i(p)=0\}\in\{0,1,2,3\}.
\end{equation}
The palettes lie in the $\F$-subspace $D\subseteq D_i$, so the rank of a set of palettes is the same over $\F$ and over $F$. To make the weight explicit, define the \emph{potentials} $\phi_1,\dots,\phi_4\in F$ of $\chi_i$ by $\phi_4=0$ and $\phi_a=\chi_i(a4)$ for $a\in\{1,2,3\}$. By linearity $\chi_i(ab)=\phi_a+\phi_b$ for every palette $ab$, so $\chi_i(ab)=0$ if and only if $\phi_a=\phi_b$. The \emph{type} of $\chi_i$ is the partition of~$4$ given by the sizes of the classes of colours with equal potentials. The palettes annihilated by $\chi_i$ are those contained in a class, and they span a space of dimension $4-c_i$, where $c_i$ is the number of classes. Hence
\[
  w_i=c_i-1,
\]
and the types $4$, $3+1$, $2+2$, $2+1+1$ and $1+1+1+1$ have the weights $0,1,1,2,3$. We call the position $i$ \emph{full} if $w_i=3$, that is, if $\chi_i(p)\ne 0$ for all six palettes $p$.

At a triangular position $i$ we always assume that $\chi_i(u)=0$, so that $\chi_i$ factors through the $2$-dimensional quotient $D_i/\langle u\rangle$. Its weight is
\[
  w_i=2-\rk_F\{p+\langle u\rangle\in D/\langle u\rangle:\chi_i(p)=0\}\in\{0,1,2\}.
\]
For a component $C$ of $\Gamma$ we write $W_C=\sum_{i\in V(C)}w_i$.

For a chain complex $Y$ of vector spaces over $F$ in nonnegative degrees, put $\mu(Y)=\min\{j:H_j(Y)\ne0\}$, with $\min\emptyset=\infty$. We use three properties of this number. For $s\ge0$ the shifted complex $Y[s]$, with $(Y[s])_k=Y_{k-s}$, satisfies $\mu(Y[s])=\mu(Y)+s$. For an exact sequence $0\to Y'\to Y\to Y''\to0$ of complexes, the long exact homology sequence gives $\mu(Y)\ge\min\{\mu(Y'),\mu(Y'')\}$. By the K\"unneth formula, $\mu(Y'\otimes_F Y'')=\mu(Y')+\mu(Y'')$. Our aim is the inequality $6\mu(\mathcal{C}_C)\ge W_C$. This section establishes it for triangle components, paths and even cycles, under the hypotheses stated in \Cref{lem:tri-local,prop:paths,prop:even-cycles}, and \Cref{sec:odd} treats odd cycles of length at least five, where one case remains exceptional (\Cref{prop:odd-local}).
\Needspace{7\baselineskip}
\begin{lemma}\label{lem:tri-local}
For every triangle component $\Delta\in\mathcal{T}_\Gamma$ with $\chi_i(u)=0$ for all $i\in V(\Delta)$, we have $6\mu(\mathcal{C}_\Delta)\ge W_\Delta$.
\end{lemma}

\begin{proof}
Each of the three weights is at most~$2$, so $W_\Delta\le 6$, and we have to show that $\mu(\mathcal{C}_\Delta)\ge1$ when $W_\Delta>0$. In this case some $\chi_i$ is nonzero. It is then nonzero on some palette, and $\partial:(\mathcal{C}_\Delta)_1\to(\mathcal{C}_\Delta)_0=F$ is surjective. Hence $H_0(\mathcal{C}_\Delta)=0$.
\end{proof}

On paths and even cycles we work with a coarser quantity. Let $i$ be a non-triangular position. We call $i$ \emph{zero}, \emph{weak} or \emph{strong}, and define its \emph{enlarged weight} $\tilde{w}_i$ to be $0$, $1$ or~$3$, according as the type of $\chi_i$ is $4$, is $3+1$, or is one of $2+2$, $2+1+1$ and $1+1+1+1$. Thus $i$ is zero if and only if $\chi_i=0$. At a weak position the palettes on which $\chi_i$ is nonzero are the three palettes containing one fixed colour, and their complements are the three palettes avoiding that colour. Comparing with the weights of the five types we see that $\tilde{w}_i\ge w_i$ in all cases.

\begin{lemma}\label{lem:strong-surj}
Let $i$ and $j$ be adjacent positions. If $i$ is strong, then the contraction $\iota_{\chi_i}:B_{ij}\to D_j$ given by $p\otimes p^\star\mapsto\chi_i(p)\,p^\star$ is surjective.
\end{lemma}

\begin{proof}
The map $\iota_{\chi_i}$ is the restriction of $\chi_i\otimes\id$, and its image is spanned by the palettes $p^\star$ with $\chi_i(p)\ne 0$. Regard the palettes as the edges of the complete graph $K_4$ on the four colours. A set of palettes spans $D_j$ if its edges form a connected spanning subgraph of $K_4$. If $\chi_i$ has type $2+1+1$ or $1+1+1+1$, then at most one palette is annihilated by $\chi_i$, and the complements of the others are at least five edges of $K_4$, which form a connected spanning subgraph. If $\chi_i$ has type $2+2$, the four palettes with $\chi_i(p)\ne0$ form a $4$-cycle in $K_4$. Complementation maps this $4$-cycle to itself, and a $4$-cycle is a connected spanning subgraph.
\end{proof}

\subsection{Paths}

The constructions above apply to any path whose positions $i$ carry copies $D_i$ of $D_F$ and functionals $\chi_i$, whether or not the path is a component of $\Gamma$. Its local complex is spanned by the wedges of the sets of positions with palettes that satisfy rules~(i) and~(iii) of \Cref{def:face}, and its positions have the weights~\eqref{eq:weight}. Consider such a path with positions $0,1,\dots,n-1$ in this order, where $n\ge 0$. For $a\ge0$ let $P_a$ be the local complex of the subpath with positions $a,a+1,\dots,n-1$; for $a\ge n$ this is $F$ in degree~$0$. The complex $P_{a+1}$ is the subcomplex of $P_a$ spanned by the faces that avoid position $a$, and we put $Z_a=P_a/P_{a+1}$, so that $Z_a=0$ for $a\ge n$. Let $\tilde{W}_a=\sum_{i\ge a}\tilde{w}_i$, where $\tilde{w}_i=0$ for $i\ge n$.

\begin{proposition}\label{prop:paths}
For every path of order $n\ge 0$,
\begin{align}
  6\mu(P_0) &\ge \tilde{W}_0, \label{eq:path-basic}\\
  6\mu(Z_0) &\ge \tilde{W}_0+2. \label{eq:path-quot}
\end{align}
Moreover, if no position of the path is zero and at least one position is weak, then
\begin{equation}\label{eq:path-bonus}
  6\mu(P_0)\ge\tilde{W}_0+1.
\end{equation}
\end{proposition}

\begin{proof}
We prove the three inequalities together by induction on $n$. For $n=0$ we have $P_0=F$ and $\mu(P_0)=0=\tilde{W}_0$, while $Z_0=0$ and $\mu(Z_0)=\infty$, and the hypothesis of~\eqref{eq:path-bonus} fails. Let $n\ge1$, and assume the proposition for all shorter paths, in particular for the subpaths that carry the complexes $P_a$ and $Z_a$ with $a\ge1$. We use throughout that $\tilde{w}_i\le3$.

\medskip
\emph{Step~1: proof of~\eqref{eq:path-quot}.} If $n=1$, then $Z_0=D_0[1]$ and $6\mu(Z_0)=6\ge\tilde{W}_0+2$. Let $n\ge 2$. A face that contains position~$0$ contains it as a singleton or in the dimer $\{0,1\}$, so as a graded vector space
\[
  Z_0=(D_0\otimes P_2)[1]\;\oplus\;(B_{01}\otimes P_3)[2].
\]
Deleting position~$0$ gives zero in $Z_0$. The first summand, which we call $A$, is therefore a subcomplex, and the component of the differential from the second summand to $A$ is $\iota_{\chi_1}\otimes\operatorname{incl}$, where $\operatorname{incl}$ is the inclusion $P_3\hookrightarrow P_2$.

Suppose that position~$1$ is zero or weak. By~\eqref{eq:path-basic} for the complexes $P_2$ and $P_3$,
\begin{align*}
  6\mu(A) &= 6+6\mu(P_2)\ge 6+\tilde{W}_2=\tilde{W}_0+(6-\tilde{w}_0-\tilde{w}_1)\ge\tilde{W}_0+2,\\
  6\mu(Z_0/A) &= 12+6\mu(P_3)\ge 12+\tilde{W}_3\ge\tilde{W}_0+(12-3-1-3)=\tilde{W}_0+5,
\end{align*}
and~\eqref{eq:path-quot} follows from the exact sequence $0\to A\to Z_0\to Z_0/A\to0$.

Suppose that position~$1$ is strong. Then $\iota_{\chi_1}:B_{01}\to D_0$ is surjective by \Cref{lem:strong-surj}. Let $K'=\ker\iota_{\chi_1}$ and choose a complement $L'$ of $K'$ in $B_{01}$, so that $\iota_{\chi_1}$ maps $L'$ isomorphically onto $D_0$. Then $Z_0$ is a direct sum of two complexes,
\[
  Z_0\cong (K'\otimes P_3)[2]\;\oplus\;\bigl(D_0\otimes\Cone(P_3\hookrightarrow P_2)\bigr)[1].
\]
For the first summand,~\eqref{eq:path-basic} gives $6\mu=12+6\mu(P_3)\ge 12+\tilde{W}_3\ge\tilde{W}_0+3$. The cone of the inclusion $P_3\hookrightarrow P_2$ is quasi-isomorphic to the quotient $Z_2=P_2/P_3$. If $n=2$, then $Z_2=0$. If $n\ge3$, then $6\mu(Z_2)\ge\tilde{W}_2+2$ by the induction hypothesis, and the second summand has $6\mu=6+6\mu(Z_2)\ge 8+\tilde{W}_2\ge\tilde{W}_0+2$.

\medskip
\emph{Step~2: proof of~\eqref{eq:path-basic} and~\eqref{eq:path-bonus}.} Let $n\le 2$. If $\tilde{W}_0=0$, there is nothing to prove. Otherwise some $\chi_i$ is nonzero, so $\partial:(P_0)_1\to F$ is surjective and $\mu(P_0)\ge 1$, which gives $6\mu(P_0)\ge 6\ge\tilde{W}_0$. Under the hypothesis of~\eqref{eq:path-bonus} one of the at most two positions is weak, so $\tilde{W}_0\le 4$ and $6\mu(P_0)\ge 6>\tilde{W}_0+1$.

Let $n\ge 3$. If position~$0$ is zero, then the hypothesis of~\eqref{eq:path-bonus} fails, and~\eqref{eq:path-basic} follows from the exact sequence $0\to P_1\to P_0\to Z_0\to 0$, because $6\mu(P_1)\ge\tilde{W}_1=\tilde{W}_0$ by the induction hypothesis and $6\mu(Z_0)\ge\tilde{W}_0+2$ by Step~1.

Assume from now on that position~$0$ is weak or strong. Let $S_1\subseteq P_0$ be the subcomplex spanned by the faces that avoid position~$1$. It is the tensor product $S_1=P_{\{0\}}\otimes P_2$, where $P_{\{0\}}=(F\leftarrow D_0)$ is the local complex of the single position~$0$. Since $\chi_0\ne 0$ we have $\mu(P_{\{0\}})=1$, and the K\"unneth formula and the induction hypothesis give
\[
  6\mu(S_1)=6+6\mu(P_2)\ge 6+\tilde{W}_2\ge\tilde{W}_0.
\]
Under the hypothesis of~\eqref{eq:path-bonus} we gain~$1$. If position~$0$ or position~$1$ is weak, then $\tilde{w}_0+\tilde{w}_1\le 4$ and $6+\tilde{W}_2\ge\tilde{W}_0+2$. If both are strong, then the path $2,\dots,n-1$ has no zero position and has a weak position, so $6\mu(P_2)\ge\tilde{W}_2+1$ by the induction hypothesis, and $6\mu(S_1)\ge\tilde{W}_0+1$.

It remains to prove the same two bounds for the quotient $Y=P_0/S_1$, which is spanned by the faces containing position~$1$. Such a face contains position~$1$ as a singleton, in the dimer $\{0,1\}$ or in the dimer $\{1,2\}$. As a graded vector space,
\[
  Y=\mathcal{U}\oplus\mathcal{V}\oplus\mathcal{W},\qquad
  \mathcal{U}=(D_1\otimes P_3)[1],\quad
  \mathcal{V}=(B_{01}\otimes P_3)[2],\quad
  \mathcal{W}=(B_{12}\otimes P_4)[2].
\]
Here $\mathcal{U}$ is a subcomplex, and the components of the differential from $\mathcal{V}$ and $\mathcal{W}$ to $\mathcal{U}$ are $\iota_{\chi_0}\otimes\id_{P_3}$ and $\iota_{\chi_2}\otimes\operatorname{incl}$. There are three cases.

\emph{Case~1: position~$0$ is strong.} By \Cref{lem:strong-surj}, $\iota_{\chi_0}:B_{01}\to D_1$ is surjective. Let $K_0=\ker\iota_{\chi_0}$ and let $L_0$ be a complement of $K_0$ in $B_{01}$, so that $\iota_{\chi_0}$ maps $L_0$ isomorphically onto $D_1$. Then $E_0=\mathcal{U}\oplus(L_0\otimes P_3)[2]$ is a subcomplex of $Y$. It is exact, being the cone of an isomorphism, and so $Y$ is quasi-isomorphic to
\[
  Y/E_0=(K_0\otimes P_3)[2]\;\oplus\;(B_{12}\otimes P_4)[2],
\]
a direct sum of complexes. By the induction hypothesis the first summand has $6\mu=12+6\mu(P_3)\ge 12+\tilde{W}_3\ge\tilde{W}_0+3$, and the second has $6\mu=12+6\mu(P_4)\ge 12+\tilde{W}_4\ge\tilde{W}_0$. Assume the hypothesis of~\eqref{eq:path-bonus}. If one of the positions $0,1,2,3$ is weak, which is the case when $n\le 4$, then $\tilde{w}_0+\tilde{w}_1+\tilde{w}_2+\tilde{w}_3\le 10$ and $12+\tilde{W}_4\ge\tilde{W}_0+2$. Otherwise $n\ge 5$, the path $4,\dots,n-1$ has no zero position and has a weak position, and the induction hypothesis gives $12+6\mu(P_4)\ge 12+\tilde{W}_4+1\ge\tilde{W}_0+1$.

\emph{Case~2: position~$0$ is weak and position~$2$ is zero or weak.} Then $\tilde{w}_0+\tilde{w}_1+\tilde{w}_2\le 5$. For the subcomplex $\mathcal{U}$ of $Y$ and the two summands of the quotient $Y/\mathcal{U}=\mathcal{V}\oplus\mathcal{W}$, the induction hypothesis gives
\begin{align*}
  6\mu(\mathcal{U}) &\ge 6+\tilde{W}_3\ge\tilde{W}_0+1,\\
  6\mu(\mathcal{V}) &\ge 12+\tilde{W}_3\ge\tilde{W}_0+7,\\
  6\mu(\mathcal{W}) &\ge 12+\tilde{W}_4\ge\tilde{W}_0+(12-8)=\tilde{W}_0+4.
\end{align*}

\emph{Case~3: position~$0$ is weak and position~$2$ is strong.} Let $I_0\subseteq D_1$ be the image of $\iota_{\chi_0}:B_{01}\to D_1$. It is spanned by the complements of the three palettes on which $\chi_0$ is nonzero. These complements are the three palettes avoiding one colour, so $\dim I_0=2$, and $\bar{D}_1=D_1/I_0$ has dimension one. Let $K_0=\ker\iota_{\chi_0}$ and let $L_0$ be a complement of $K_0$ in $B_{01}$, so that $\iota_{\chi_0}$ maps $L_0$ isomorphically onto $I_0$. As in Case~1, the subcomplex $E_0=(I_0\otimes P_3)[1]\oplus(L_0\otimes P_3)[2]$ of $Y$ is exact, and
\[
  Y/E_0=(K_0\otimes P_3)[2]\;\oplus\;\Bigl((\bar{D}_1\otimes P_3)[1]\oplus(B_{12}\otimes P_4)[2]\Bigr).
\]
The first summand is a complex of its own, and the component of the differential from $(B_{12}\otimes P_4)[2]$ to $(\bar{D}_1\otimes P_3)[1]$ is $\bar{\iota}_{\chi_2}\otimes\operatorname{incl}$, where $\bar{\iota}_{\chi_2}$ is the composite $B_{12}\to D_1\to\bar{D}_1$ of $\iota_{\chi_2}$ and the projection. Position~$2$ is strong, so $\iota_{\chi_2}$ is surjective by \Cref{lem:strong-surj}, and hence so is $\bar{\iota}_{\chi_2}$. Let $K_2=\ker\bar{\iota}_{\chi_2}$ and let $L_2$ be a complement of $K_2$ in $B_{12}$, mapped isomorphically onto $\bar{D}_1$. Then $Y/E_0$ is the direct sum of the three complexes $(K_0\otimes P_3)[2]$, $(K_2\otimes P_4)[2]$ and $\bigl(\bar{D}_1\otimes\Cone(P_4\hookrightarrow P_3)\bigr)[1]$, and the last one is quasi-isomorphic to $(\bar{D}_1\otimes Z_3)[1]$. Since $\tilde{w}_0+\tilde{w}_1+\tilde{w}_2\le 7$, the induction hypothesis gives
\begin{align*}
  6\mu\bigl((K_0\otimes P_3)[2]\bigr) &\ge 12+\tilde{W}_3\ge\tilde{W}_0+5,\\
  6\mu\bigl((K_2\otimes P_4)[2]\bigr) &\ge 12+\tilde{W}_4\ge\tilde{W}_0+2,\\
  6\mu\bigl((\bar{D}_1\otimes Z_3)[1]\bigr) &= 6+6\mu(Z_3)\ge 8+\tilde{W}_3\ge\tilde{W}_0+1.
\end{align*}
If $n=3$, then $Z_3=0$ and the third complex is exact.

In Case~1 we have obtained $6\mu(Y)\ge\tilde{W}_0$, and $6\mu(Y)\ge\tilde{W}_0+1$ under the hypothesis of~\eqref{eq:path-bonus}. In Cases~2 and~3 we have $6\mu(Y)\ge\tilde{W}_0+1$ without further hypothesis. Together with the bounds for $S_1$ this completes the induction.
\end{proof}

\subsection{Cycles without triples and even cycles}

For a cycle $C$ of $\Gamma$ with functionals $\chi_i$ at non-triangular positions we write $\tilde{W}_C=\sum_{i\in V(C)}\tilde{w}_i$.

\begin{proposition}\label{prop:even-cycles}
Let $C$ be a cycle of length $n\ge 4$, and let $X$ be the complex spanned by the wedges of all sets $\{(i,p_i):i\in I\}$ with $I\subseteq V(C)$ that satisfy rule~\textup{(i)} of \Cref{def:face} and whose runs have length~$1$ or~$2$.
\begin{enumerate}
  \item If $C$ has at least one zero position, or at least two weak positions, then $6\mu(X)\ge\tilde{W}_C$.
  \item If $n$ is even, then $6\mu(X)\ge\tilde{W}_C$ and $6\mu(\mathcal{C}_C)\ge\tilde{W}_C\ge W_C$.
\end{enumerate}
\end{proposition}

\begin{proof}
We decompose $X$ according to the role of one position in a face and apply \Cref{prop:paths} to the pieces. Let $s$ be a position of $C$, to be chosen later, and write $s-1$ and $s+1$ for its neighbours. Let $P\subseteq X$ be the subcomplex spanned by the faces that avoid $s$; it is the local complex of the path $C-s$ of order $n-1$. In the quotient $X/P$ the faces that contain $s$ as a singleton span a subcomplex $N_s$, which is the complex of the path $C-\{s-1,s,s+1\}$ tensored with $D_s$ and shifted by~$1$. The quotient $(X/P)/N_s$ is the direct sum of two complexes, one for each of the dimers $\{s-1,s\}$ and $\{s,s+1\}$. Each is the complex of the path obtained from $C$ by deleting the dimer and its two neighbours, tensored with the space of the dimer and shifted by~$2$. Four positions are deleted, so by~\eqref{eq:path-basic} each of the two has $6\mu\ge 12+(\tilde{W}_C-12)=\tilde{W}_C$. Consequently
\begin{equation}\label{eq:cycle-min}
  6\mu(X)\ge\min\{6\mu(P),\,6\mu(N_s),\,\tilde{W}_C\}.
\end{equation}

For~(i), suppose first that $C$ has a zero position, and let $s$ be one. Then~\eqref{eq:path-basic} gives $6\mu(P)\ge\tilde{W}_C$ and $6\mu(N_s)\ge 6+(\tilde{W}_C-0-3-3)=\tilde{W}_C$. Suppose next that $C$ has no zero position and at least two weak positions, and let $s$ be weak. The path $C-s$ has no zero position and has a weak position, so~\eqref{eq:path-bonus} gives $6\mu(P)\ge(\tilde{W}_C-1)+1=\tilde{W}_C$. If one of the neighbours $s\pm 1$ is weak, then $\tilde{w}_{s-1}+\tilde{w}_s+\tilde{w}_{s+1}\le 5$, and~\eqref{eq:path-basic} gives $6\mu(N_s)\ge 6+(\tilde{W}_C-5)=\tilde{W}_C+1$. If both neighbours are strong, then the path $C-\{s-1,s,s+1\}$ has no zero position and still has a weak position, so~\eqref{eq:path-bonus} gives $6\mu(N_s)\ge 6+(\tilde{W}_C-7)+1=\tilde{W}_C$. In each case~(i) follows from~\eqref{eq:cycle-min}.

For~(ii), let $n$ be even. By~(i) we may assume that no position is zero and at most one is weak. If every position is strong, then $\tilde{W}_C=3n$, and for any $s$ we get $6\mu(P)\ge 3n-3$ and $6\mu(N_s)\ge 6+(3n-9)=3n-3$. If exactly one position is weak, we take it as $s$. Then $\tilde{W}_C=3n-2$, while $6\mu(P)\ge 3n-3$ and $6\mu(N_s)\ge 6+(3n-2-7)=3n-3$. In both cases $6\mu(X)\ge 3n-3$ by~\eqref{eq:cycle-min}. Since $n$ is even, $3n$ is a multiple of~$6$, and therefore $6\mu(X)\ge 3n\ge\tilde{W}_C$.

It remains to compare $X$ with its subcomplex $\mathcal{C}_C$. They differ only if $n$ is divisible by~$3$, say $n=3\ell$, where $\ell\ge 2$ is even. The faces with the excluded pattern then have degree $2\ell$, so $X/\mathcal{C}_C$ is concentrated in degree $2\ell$ and $H_j(\mathcal{C}_C)=H_j(X)$ for all $j\le 2\ell-2$. Because $\ell\ge 2$,
\[
  2\ell-1\ge\frac{3\ell}{2}=\frac{3n}{6}\ge\frac{\tilde{W}_C}{6},
\]
so every $j<\tilde{W}_C/6$ satisfies $j\le2\ell-2$ and $H_j(\mathcal{C}_C)=H_j(X)=0$. This proves $6\mu(\mathcal{C}_C)\ge\tilde{W}_C$, and $\tilde{W}_C\ge W_C$ because $\tilde{w}_i\ge w_i$.
\end{proof}

\section{Odd cycles of length at least five}\label{sec:odd}

Throughout this section $C$ is an odd cycle of $\Gamma$ of length $n=2m+1\ge 5$, with positions indexed by $\mathbb{Z}_n$ and with functionals $\chi_i\in D_i^\vee$ over $F$. We write $K_i=\ker\chi_i\subseteq D_i$, and we use the weights $w_i$ of~\eqref{eq:weight}, the enlarged weights $\tilde{w}_i$, and their sums $W_C$ and $\tilde{W}_C$ over the positions of $C$. Let $X$ be the complex of \Cref{prop:even-cycles}, whose faces have runs of length~$1$ or~$2$, and let $X'\supseteq X$ be the complex spanned by the wedges of all sets $\{(i,p_i):i\in I\}$ with $I\subseteq V(C)$ that satisfy rule~(i) of \Cref{def:face}, whose runs have length at most~$3$, and which have at most one triple. By rule~(iv) of \Cref{def:face}, the local complex of $C$ is the truncation $\mathcal{C}_C=X'_{\le m+1}$ of $X'$ to degrees at most $m+1$.

\begin{proposition}\label{prop:odd-local}
Let $j<W_C/6$. Then $H_j(\mathcal{C}_C)=0$, except possibly when $j=m$, every position of $C$ is full, and all functionals $\chi_i$ are proportional to a single covector $\chi\in D_F^\vee$.
\end{proposition}

Since $W_C\le 3n=6m+3$, every integer $j<W_C/6$ satisfies $j\le m$. The truncation changes homology only in degrees above $m$, so $H_j(\mathcal{C}_C)=H_j(X')$ for all $j\le m$, and we may work with $X'$. The proof of \Cref{prop:odd-local} takes up the rest of this section. \Cref{lem:odd-rep} shows that homology below $W_C/6$ can only occur in degree $m$ and is then carried by products of kernel vectors. \Cref{lem:all-full} shows that all positions are then full, and the proportionality of the functionals is proved at the end.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:odd-rep}
Suppose that $H_j(X')\ne 0$ for some $j<W_C/6$. Then $j=m$ and $W_C\ge 3n-2$. Moreover, if the positions of $C$ are numbered $0,1,\dots,2m$ around $C$ so that $w_0$ is the smallest weight, then every class in $H_m(X')$ is represented by a cycle in $K_1\otimes K_3\otimes\cdots\otimes K_{2m-1}$.
\end{lemma}

\begin{proof}
The proof has five steps. Steps~1 and~2 pass from $X'$ to $X$ and determine $j$, Steps~3 and~4 pass from $X$ to the complex of a path, and Step~5 treats this path.

\medskip
\emph{Step~1: the map $H_j(X)\to H_j(X')$ is surjective for every $j<W_C/6$.} The quotient $X'/X$ is spanned by the faces with a triple, and deleting a position of the triple gives zero in $X'/X$. Hence $X'/X$ is the direct sum, over the $n$ possible triples $\{i-1,i,i+1\}$, of the complexes obtained from the local complex of the path $C-\{i-2,\dots,i+2\}$ by tensoring with $B_{i-1,i,i+1}$ and shifting by~$3$. This path has $n-5$ positions; for $n=5$ its complex is $F$ in degree~$0$. By~\eqref{eq:path-basic},
\[
  6\mu(X'/X)\ge 18+(\tilde{W}_C-15)=\tilde{W}_C+3>W_C,
\]
so $H_j(X'/X)=0$ for every $j<W_C/6$, and the claim follows from the exact homology sequence.

\medskip
\emph{Step~2: we have $j=m$ and $W_C\ge 3n-2$.} By Step~1, $H_j(X)\ne0$. If $C$ had a zero position or two weak positions, then \Cref{prop:even-cycles}(i) would give $6\mu(X)\ge\tilde{W}_C\ge W_C>6j$, contrary to $H_j(X)\ne0$. So no position is zero and at most one is weak, and $\tilde{W}_C\ge 3n-2$. Let $s$ be the weak position if there is one, and any position otherwise. The paths $C-s$ and $C-\{s-1,s,s+1\}$ consist of strong positions, so in~\eqref{eq:cycle-min} we have $6\mu(P)\ge 3(n-1)=6m$ and $6\mu(N_s)\ge 6+3(n-3)=6m$. Hence $6\mu(X)\ge 6m$ and $j\ge m$. Since also $j\le m$, we get $j=m$ and $W_C>6m$, that is, $W_C\ge 6m+1=3n-2$.

\medskip
\emph{Step~3: the positions $1,\dots,2m$ are strong.} Number the positions as in the statement. We have $\sum_{i}(3-w_i)=3n-W_C\le 2$. If $w_i\le1$ for some $i\ne0$, then also $w_0\le1$ and this sum would be at least~$4$. So $w_i\ge 2$ for $i=1,\dots,2m$, which means that $\chi_i$ has type $2+1+1$ or $1+1+1+1$, and these positions are strong.

\medskip
\emph{Step~4: the map $H_m(P)\to H_m(X)$ is surjective, where $P\subseteq X$ is the local complex of the path $1,2,\dots,2m$.} We show that $H_m(Y)=0$ for $Y=X/P$. For a set $J$ of consecutive positions write $P_J$ for the local complex of the path on $J$. As in the proof of \Cref{prop:even-cycles}, $Y$ has the subcomplex $N_0=(D_0\otimes P_{\{2,\dots,2m-1\}})[1]$ with quotient
\[
  Y/N_0=(B_{0,1}\otimes P_{\{3,\dots,2m-1\}})[2]\;\oplus\;(B_{2m,0}\otimes P_{\{2,\dots,2m-2\}})[2].
\]
Each of the two paths in $Y/N_0$ has $2m-3$ positions, all strong, so by~\eqref{eq:path-basic} its complex has $6\mu\ge 6m-9$ and hence $\mu\ge m-1$. Thus $\mu(Y/N_0)\ge m+1$, and the homology sequence of $N_0\subseteq Y$ contains
\[
  H_{m+1}(Y/N_0)\xrightarrow{\;\delta\;} H_m(N_0)\longrightarrow H_m(Y)\longrightarrow H_m(Y/N_0)=0.
\]
It suffices to show that the connecting map $\delta$ is surjective. On the first summand of $Y/N_0$ it is the map
\[
  \iota_{\chi_1}\otimes\operatorname{incl}_*:B_{0,1}\otimes H_{m-1}(P_{\{3,\dots,2m-1\}})\to D_0\otimes H_{m-1}(P_{\{2,\dots,2m-1\}})=H_m(N_0).
\]
Position~$1$ is strong, so $\iota_{\chi_1}:B_{0,1}\to D_0$ is surjective by \Cref{lem:strong-surj}. The cokernel of the inclusion $P_{\{3,\dots,2m-1\}}\hookrightarrow P_{\{2,\dots,2m-1\}}$ is the complex $Z_0$ of the path $2,\dots,2m-1$ in the notation of \Cref{prop:paths}. This path has $2m-2$ positions, all strong, so~\eqref{eq:path-quot} gives $6\mu\ge(6m-6)+2$ for the cokernel. Its homology therefore vanishes in degree $m-1$, and $\operatorname{incl}_*$ is surjective on $H_{m-1}$. Hence $\delta$ is surjective.

\medskip
\emph{Step~5: a statement about paths.} By Steps~1 and~4 the maps $H_m(P)\to H_m(X)\to H_m(X')$ are surjective. The lemma therefore follows from the case $\ell=m$ of the following claim, applied to the path $1,\dots,2m$.

\textit{Claim.} Let $P$ be the local complex of a path with positions $1,2,\dots,2\ell$, where $\ell\ge1$, all of weight at least~$2$. Let $P'\supseteq P$ be the complex spanned by the wedges of the sets on this path that satisfy rule~(i) of \Cref{def:face}, have runs of length at most~$3$ and have at most one triple. Then every cycle of degree $\ell$ in $P$ is homologous in $P'$ to a cycle in $K_1\otimes K_3\otimes\cdots\otimes K_{2\ell-1}$.

For the path $1,\dots,2m$ of $C$ we have $P'\subseteq X'$. We prove the claim by induction on $\ell$. All positions of the path are strong, as in Step~3. Let $\ell=1$. A cycle of degree~$1$ is a sum $x_1+x_2$ with $x_1\in D_1$ and $x_2\in D_2$. Since position~$1$ is strong, \Cref{lem:strong-surj} gives $z\in B_{12}$ with $\iota_{\chi_1}(z)=x_2$. Then $x_1+x_2+\partial z$ lies in $D_1$, and being a cycle it lies in $K_1$.

Let $\ell\ge 2$. Write $P_{\ge k}$ for the local complex of the path $k,k+1,\dots,2\ell$, and let $S_2\subseteq P$ be the subcomplex spanned by the faces that avoid position~$2$, so that $S_2=P_{\{1\}}\otimes P_{\ge 3}$ with $P_{\{1\}}=(F\leftarrow D_1)$. The quotient $P/S_2$ is spanned by the faces that contain position~$2$ as a singleton, in the dimer $\{1,2\}$ or in the dimer $\{2,3\}$. The faces of the first two kinds span a subcomplex $A$ of $P/S_2$, and the quotient map is the projection
\[
  \pi:P/S_2\longrightarrow(B_{23}\otimes P_{\ge 5})[2]
\]
onto the faces that contain the dimer $\{2,3\}$. As a graded vector space $A=(D_2\otimes P_{\ge 4})[1]\oplus(B_{12}\otimes P_{\ge 4})[2]$, and the component of the differential from the second summand to the first is $\iota_{\chi_1}\otimes\id$. The map $\iota_{\chi_1}:B_{12}\to D_2$ is surjective by \Cref{lem:strong-surj}. Let $K'_1$ be its kernel and $L_1$ a complement of $K'_1$ in $B_{12}$. As in Case~1 of the proof of \Cref{prop:paths}, the subcomplex $(D_2\otimes P_{\ge 4})[1]\oplus(L_1\otimes P_{\ge 4})[2]$ of $A$ is exact, and $A$ is quasi-isomorphic to $(K'_1\otimes P_{\ge 4})[2]$. The path $4,\dots,2\ell$ has $2\ell-3$ strong positions, so $6\mu(P_{\ge 4})\ge 6\ell-9$ and $\mu(A)\ge 2+(\ell-1)=\ell+1$. Consequently $\pi$ induces an isomorphism on $H_\ell$.

The contraction $\iota_{\chi_1}:B_{123}\to B_{23}$ sends $p\otimes p^\star\otimes p$ to $\chi_1(p)(p^\star\otimes p)$. Its image therefore contains every generator $p^\star\otimes p$ of $B_{23}$ for which $\chi_1(p)\ne 0$. Since $w_1\ge 2$, at most one palette is annihilated by $\chi_1$. If there is such a palette $p_0$, then $p_0^\star\otimes p_0=\sum_{p\ne p_0}p^\star\otimes p$ by~\eqref{eq:dimer-sum}, so this generator also lies in the image. Thus $\iota_{\chi_1}$ is surjective.

Now let $\alpha$ be a cycle of degree $\ell$ in $P$, and write $\pi(\alpha+S_2)=\sum_\nu u_\nu\otimes\gamma_\nu$, where $(u_\nu)$ is a basis of $B_{23}$ and the $\gamma_\nu$ are chains of $P_{\ge5}$. Since $\pi(\alpha+S_2)$ is a cycle, each $\gamma_\nu$ is a cycle. Choose $\tilde u_\nu\in B_{123}$ with $\iota_{\chi_1}(\tilde u_\nu)=u_\nu$, and put $\beta=\sum_\nu\tilde u_\nu\otimes\gamma_\nu$. The faces of $\beta$ contain the triple $\{1,2,3\}$, avoid position~$4$ and contain no other triple, so $\beta$ is a chain of $P'$. Because the $\gamma_\nu$ are cycles, $\partial\beta=\sum_\nu(\partial\tilde u_\nu)\otimes\gamma_\nu$, and $\partial\tilde u_\nu$ has three components, in $B_{23}$, in $D_1\otimes D_3$ and in $B_{12}$. Thus $\partial\beta$ is a chain of $P$. Its component in $B_{23}\otimes P_{\ge5}$ is $\sum_\nu u_\nu\otimes\gamma_\nu$, its component in $D_1\otimes D_3\otimes P_{\ge5}$ lies in $S_2$, and its component in $B_{12}\otimes P_{\ge5}$ is mapped to zero by $\pi$. So $\alpha'=\alpha+\partial\beta$ is a cycle of $P$ with $\pi(\alpha'+S_2)=0$. As $\pi$ is an isomorphism on $H_\ell$, the class of $\alpha'$ in $H_\ell(P/S_2)$ is zero, and by the exact homology sequence $\alpha'$ is homologous in $P$ to a cycle of $S_2=P_{\{1\}}\otimes P_{\ge 3}$.

By the K\"unneth formula $H_\ell(P_{\{1\}}\otimes P_{\ge 3})=K_1\otimes H_{\ell-1}(P_{\ge 3})$, since the homology of $P_{\{1\}}$ is $K_1$ in degree~$1$. So the cycle of $S_2$ just found is homologous in $S_2$ to a sum $\sum_\lambda k_\lambda\otimes\zeta_\lambda$ with $k_\lambda\in K_1$ and cycles $\zeta_\lambda$ of degree $\ell-1$ in $P_{\ge3}$. By the induction hypothesis for the path $3,\dots,2\ell$, each $\zeta_\lambda$ is homologous, by the boundary of a chain $y_\lambda$ with at most one triple, to a cycle in $K_3\otimes K_5\otimes\cdots\otimes K_{2\ell-1}$. The faces of $k_\lambda\otimes y_\lambda$ avoid position~$2$, so they have position~$1$ as a singleton and still at most one triple, and $\partial(k_\lambda\otimes y_\lambda)=k_\lambda\otimes\partial y_\lambda$ because $\chi_1(k_\lambda)=0$. Hence $\alpha$ is homologous in $P'$ to a cycle in $K_1\otimes K_3\otimes\cdots\otimes K_{2\ell-1}$. This proves the claim and the lemma.
\end{proof}

We now introduce the tools for the rest of the proof of \Cref{prop:odd-local}. A \emph{cocycle} of degree $k$ of a chain complex $Y$ is a linear form on $Y_k$ that vanishes on $\partial(Y_{k+1})$. A cocycle induces a linear form on $H_k(Y)$, and every linear form on $H_k(Y)$ is induced by a cocycle.

A \emph{placement} is an independent set $I\subset\mathbb{Z}_n$ of $m$ positions of $C$. The positions outside $I$ are single positions between two positions of $I$, except for one pair of adjacent positions, the \emph{double gap} of $I$. Let $i\in I$ be adjacent to a position $j$ of the double gap. Then $(I\setminus\{i\})\cup\{j\}$ is again a placement, and we say that it arises from $I$ by the \emph{move} $i\to j$. No position of $I'=I\setminus\{i\}$ is adjacent to $i$ or to $j$. A move shifts the double gap by two positions, and since $n$ is odd, any two placements are connected by a sequence of moves.

Let $\psi$ be a cocycle of degree $m$ of $X'$. Fix a placement $I$, a move $i\to j$ and vectors $k_t\in K_t$ for $t\in I'$, and put $\kappa=\bigwedge_{t\in I'}k_t$. The \emph{slice forms} $f_i\in D_i^\vee$ and $f_j\in D_j^\vee$ are defined by $f_i(x)=\psi(x\wedge\kappa)$ and $f_j(y)=\psi(y\wedge\kappa)$. Let $p$ be a palette, and regard $p$ as a vector of $D_i$ and $p^\star$ as a vector of $D_j$. The chain $p\wedge p^\star\wedge\kappa$ lies in $X'_{m+1}$, and since $\chi_t(k_t)=0$ for $t\in I'$ its boundary is $\bigl(\chi_i(p)\,p^\star+\chi_j(p^\star)\,p\bigr)\wedge\kappa$. Applying $\psi$ we obtain the \emph{transfer identity}
\begin{equation}\label{eq:transfer}
  \chi_j(p^\star)\,f_i(p)=\chi_i(p)\,f_j(p^\star)\qquad\text{for every palette }p.
\end{equation}

A \emph{kernel product} on a placement $I$ is a wedge $\bigwedge_{t\in I}k_t$ with $k_t\in K_t$; it is a cycle of $X'$. Suppose that the position $j$ of a move $i\to j$ is strong, and let $x\in K_i$. By \Cref{lem:strong-surj} there is $z\in B_{ij}$ with $\iota_{\chi_j}(z)=x$. Then $\partial z=x+y$ with $y=\iota_{\chi_i}(z)\in D_j$, and $0=\partial^2z=\chi_i(x)+\chi_j(y)=\chi_j(y)$ shows that $y\in K_j$. Hence $\partial(z\wedge\kappa)=x\wedge\kappa+y\wedge\kappa$ for every wedge $\kappa$ of kernel vectors on $I'$, so every kernel product on $I$ is homologous to a kernel product on the new placement that has the same vectors on $I'$. If $i$ is strong as well, the same holds in the other direction. We conclude that a move $i\to j$ between two strong positions has the following two properties.
\begin{enumerate}
  \item The classes of the kernel products on $I$ and the classes of the kernel products on $(I\setminus\{i\})\cup\{j\}$ span the same subspace of $H_m(X')$.
  \item For every $t\in I'$, the restrictions to $K_t$ of the slice forms at $t$ span the same subspace of $K_t^\vee$ for the two placements, where the slice forms at $t$ are the forms $x\mapsto\psi(x\wedge\kappa')$ and $\kappa'$ ranges over the kernel products on the other $m-1$ positions of the placement.
\end{enumerate}

\begin{lemma}\label{lem:all-full}
Under the hypotheses of \Cref{lem:odd-rep}, every position of $C$ is full.
\end{lemma}

\begin{proof}
Number the positions as in \Cref{lem:odd-rep}, and let $\psi$ be a cocycle of degree $m$ of $X'$ that is nonzero on some class of $H_m(X')$. By \Cref{lem:odd-rep}, $\psi$ is nonzero on some kernel product on the placement $\{1,3,\dots,2m-1\}$. Since $W_C\ge 3n-2$, the weights fall short of~$3$ by at most~$2$ in total. Suppose that some position is not full. Then the positions that are not full are either one position of type $3+1$ or $2+2$, or at most two positions of type $2+1+1$. We distinguish two cases, according to whether a position of type $3+1$ occurs. In each case we find a placement on which, by the transfer identity, $\psi$ vanishes on all kernel products, while by property~(i) it is nonzero on one of them.

\emph{Case~1: every position is strong.} Then all moves are moves between strong positions. By property~(i) and the connectedness of the placements under moves, $\psi$ is nonzero on some kernel product on every placement. At most two positions are not full and $n\ge 5$, so there are adjacent positions $i$ and $j$ such that $i$ is not full and $j$ is full. Let $I$ be the placement that contains $i$ and whose double gap contains $j$, fix kernel vectors on $I'=I\setminus\{i\}$, and consider the slice forms $f_i$ and $f_j$. The type of $\chi_i$ is $2+1+1$ or $2+2$. Let $ab$ be a palette with $\chi_i(ab)=0$, and let $c,d$ be the other two colours. For both types,
\[
  \chi_i(ac)=\chi_i(bc)\ne 0\qquad\text{and}\qquad\chi_i(ad)=\chi_i(bd)\ne 0.
\]
The transfer identity~\eqref{eq:transfer} for $p=ab$ reads $\chi_j(cd)f_i(ab)=0$, so $f_i(ab)=0$ because $j$ is full. By linearity $f_i(ac)=f_i(bc)$ and $f_i(ad)=f_i(bd)$. Applying~\eqref{eq:transfer} to $p=ac,bc$ and to $p=ad,bd$ we get
\begin{align*}
  \frac{f_j(bd)}{\chi_j(bd)}&=\frac{f_i(ac)}{\chi_i(ac)}=\frac{f_i(bc)}{\chi_i(bc)}=\frac{f_j(ad)}{\chi_j(ad)},\\
  \frac{f_j(bc)}{\chi_j(bc)}&=\frac{f_i(ad)}{\chi_i(ad)}=\frac{f_i(bd)}{\chi_i(bd)}=\frac{f_j(ac)}{\chi_j(ac)}.
\end{align*}
Let $\xi_x$ and $\eta_x$, for a colour $x$, be the potentials of $\chi_j$ and of $f_j$, so that $\chi_j(xy)=\xi_x+\xi_y$ and $f_j(xy)=\eta_x+\eta_y$. The four values $\xi_x$ are pairwise distinct because $j$ is full. The first line says that the points $(\xi_a,\eta_a)$, $(\xi_b,\eta_b)$, $(\xi_d,\eta_d)$ of $F^2$ are collinear, and the second line says the same for $(\xi_a,\eta_a)$, $(\xi_b,\eta_b)$, $(\xi_c,\eta_c)$. The two lines share two distinct points, so all four points lie on one line $\eta=\lambda\xi+\varepsilon$, and $f_j=\lambda\chi_j$. Thus $f_j$ vanishes on $K_j$, whatever the kernel vectors on $I'$ are. This means that $\psi$ vanishes on all kernel products on the placement $(I\setminus\{i\})\cup\{j\}$, a contradiction.

\emph{Case~2: some position is weak.} A weak position has weight~$1$, so it is the only position that is not full, and it is position~$0$. All moves that avoid position~$0$ are moves between full positions. Let $d$ be the colour such that $\chi_0$ is nonzero on the palettes $ad,bd,cd$, where $\{a,b,c,d\}=\{1,2,3,4\}$. Then $\chi_0$ vanishes on $ab,bc,ac$, and these three palettes span $K_0$.

Consider the placement $I=\{1,3,\dots,2m-1\}$, whose double gap is $\{2m,0\}$, and the move $1\to 0$. Fix kernel vectors at the positions $3,5,\dots,2m-1$. For $p\in\{ab,bc,ac\}$ the transfer identity gives $\chi_1(p^\star)f_0(p)=\chi_0(p)f_1(p^\star)=0$, so $f_0(p)=0$, because position~$1$ is full. Hence $f_0$ vanishes on $K_0$, and $f_0=\lambda\chi_0$ for some $\lambda\in F$. For $p\in\{ad,bd,cd\}$ the transfer identity now gives $\chi_1(p^\star)\lambda\chi_0(p)=\chi_0(p)f_1(p^\star)$, and so $f_1(p^\star)=\lambda\chi_1(p^\star)$. Thus $f_1-\lambda\chi_1$ vanishes on $ab,bc,ac$. Let $h\in D^\vee$ be the linear form that equals~$1$ on $ad,bd,cd$ and vanishes on $ab,bc,ac$. Then $f_1-\lambda\chi_1$ is a multiple of $h$. We have shown that, for the placement $I$, the restriction to $K_1$ of every slice form at position~$1$ is a multiple of $h|_{K_1}$.

Now perform the moves $2\ell-1\to 2\ell$ for $\ell=m,m-1,\dots,2$, in this order. They lead from $I$ to the placement $I^*=\{1,4,6,\dots,2m\}$, whose double gap is $\{2,3\}$, and they are moves between full positions that do not involve position~$1$. By property~(i), $\psi$ is nonzero on some kernel product on $I^*$. By property~(ii), for every choice of kernel vectors at $4,6,\dots,2m$ the slice form $f_1$ at position~$1$ satisfies $f_1|_{K_1}=\nu h|_{K_1}$ for some $\nu\in F$. Then $f_1=\nu h+\lambda\chi_1$ for some $\lambda\in F$, and $f_1(p)=\lambda\chi_1(p)$ for $p\in\{ab,bc,ac\}$. The transfer identity for the move $1\to 2$ and these palettes gives $\chi_2(p^\star)\lambda\chi_1(p)=\chi_1(p)f_2(p^\star)$, hence $f_2(p^\star)=\lambda\chi_2(p^\star)$, since $\chi_1(p)\ne0$. The palettes $p^\star$ are $cd,ad,bd$, and they form a basis of $D$. Therefore $f_2=\lambda\chi_2$, which vanishes on $K_2$. So $\psi$ vanishes on all kernel products on the placement $\{2,4,\dots,2m\}$. This placement arises from $I^*$ by the move $1\to 2$ between full positions, and by property~(i) $\psi$ is nonzero on one of its kernel products, a contradiction.
\end{proof}

For the rest of this section we suppose that
\begin{equation}\tag{A}\label{eq:standing}
  H_j(\mathcal{C}_C)\ne 0\qquad\text{for some }j<W_C/6.
\end{equation}
Then $j=m$ and every position of $C$ is full, by \Cref{lem:odd-rep,lem:all-full}. We fix a cocycle $\psi$ of degree $m$ of $X'$ that is nonzero on some class of $H_m(X')$, and we attach to it a space $V_*$ of functions on the set of palettes. This space is used again in \Cref{sec:small-odd}. All moves are now moves between full positions, so by \Cref{lem:odd-rep} and property~(i), $\psi$ is nonzero on some kernel product on every placement.

Let $i$ be a position. A linear form $\varphi\in K_i^\vee$ has an extension $\tilde{\varphi}\in D_i^\vee$, unique up to a multiple of $\chi_i$, and since $i$ is full we can form the function $\rho=\tilde{\varphi}/\chi_i$ on the six palettes, $\rho(p)=\tilde{\varphi}(p)/\chi_i(p)$. Another extension changes $\rho$ by an additive constant. Thus $\varphi$ determines the class $[\rho]$ of $\rho$ modulo constant functions, the map $\varphi\mapsto[\rho]$ is linear, and $[\rho]=0$ if and only if $\varphi=0$. For a placement $I$ that contains $i$, let $V_i(I)$ be the span of the classes $[\rho]$ obtained from the restrictions $f_i|_{K_i}$ of the slice forms $f_i(x)=\psi(x\wedge\kappa)$, where $\kappa$ ranges over the kernel products on $I\setminus\{i\}$.

The space $V_i(I)$ is the same for all placements $I$ that contain $i$. Indeed, the sets $I\setminus\{i\}$ are the independent sets of size $m-1$ of the path $C-\{i-1,i,i+1\}$, which has $2m-2$ positions. Number these positions $1,\dots,2m-2$ along the path, and let $a_1<\dots<a_{m-1}$ be such a set. Then $a_t\ge 2t-1$, and we can shift $a_1$ to~$1$, then $a_2$ to~$3$, and so on, one step at a time. Each step is a move of the placement that does not involve $i$, and it leaves $V_i(I)$ unchanged by property~(ii). We write $V_i$ for this common space. It is nonzero, because $\psi$ is nonzero on some kernel product on a placement containing $i$.

Next we compare $V_i$ and $V_{i+1}$. Let $I$ be the placement that contains $i$ and has the double gap $\{i+1,i+2\}$. Dividing the transfer identity~\eqref{eq:transfer} for the move $i\to i+1$ by $\chi_i(p)\chi_{i+1}(p^\star)$ gives
\[
  \frac{f_i(p)}{\chi_i(p)}=\frac{f_{i+1}(p^\star)}{\chi_{i+1}(p^\star)}.
\]
For a function $\rho$ on the palettes define $\rho^\star$ by $\rho^\star(p)=\rho(p^\star)$. The displayed equation says that if $\rho$ is the function of $f_i$, then $\rho^\star$ is the function of $f_{i+1}$, for the same kernel vectors on $I\setminus\{i\}$. Hence $[\rho]\in V_i$ if and only if $[\rho^\star]\in V_{i+1}$. Applying this twice gives $V_i=V_{i+2}$ for all $i$. Because $n$ is odd, all the spaces $V_i$ coincide with a single nonzero space $V_*$, which is invariant under $\rho\mapsto \rho^\star$.

\begin{proof}[Proof of \Cref{prop:odd-local}]
We assume~\eqref{eq:standing} and keep the notation $\psi$ and $V_*$ introduced above. It remains to show that the functionals $\chi_i$ are proportional. Choose a nonzero class $[\rho]\in V_*$. Then $\rho$ is not constant on the six palettes, and for every $i\in\mathbb{Z}_n$ the function $p\mapsto \rho(p)\chi_i(p)$ is the restriction of a linear form $f_i\in D_i^\vee$. On the basis $e_1,e_2,e_3$ of $D$, the linearity of $f_i$ on $e_a+e_b$ for $a\ne b$ gives
\[
  \rho(e_a+e_b)\bigl(\chi_i(e_a)+\chi_i(e_b)\bigr)=\rho(e_a)\chi_i(e_a)+\rho(e_b)\chi_i(e_b),
\]
or equivalently, in characteristic~$2$,
\[
  \bigl(\rho(e_a+e_b)+\rho(e_a)\bigr)\chi_i(e_a)=\bigl(\rho(e_a+e_b)+\rho(e_b)\bigr)\chi_i(e_b).
\]
Suppose that $\rho(e_a)\ne \rho(e_b)$. Then one of the two bracketed coefficients is nonzero, and so are both, because $\chi_i(e_a)$ and $\chi_i(e_b)$ are nonzero. The ratio $\chi_i(e_a)/\chi_i(e_b)$ is then determined by $\rho$ and is the same for all $i$. The three values $\rho(e_1),\rho(e_2),\rho(e_3)$ are not all equal, since otherwise $f_i$ would agree with a multiple of $\chi_i$ on the basis $e_1,e_2,e_3$, and $\rho$ would be constant. So $\rho(e_a)\ne \rho(e_b)$ for at least two of the three pairs $\{a,b\}$, and the ratios $\chi_i(e_1):\chi_i(e_2):\chi_i(e_3)$ are the same for all $i$. Thus all $\chi_i$ are proportional to one of them.
\end{proof}

\section{Aligned odd cycles of lengths five and seven}\label{sec:small-odd}

An odd cycle $C$ of $\Gamma$ of length $n=2m+1\ge 5$, with functionals $\chi_i$ over $F$, is \emph{aligned} if every position of $C$ is full and $\chi_i=\lambda_i\chi$ for a single covector $\chi\in D_F^\vee$ and scalars $\lambda_i\in F^\times$. This is the case left open by \Cref{prop:odd-local}. We show that an aligned cycle of length five has no homology in degree~$2$, and that an aligned cycle of length seven has homology in degree~$3$ only if $\chi(u)=0$.

Let $C$ be aligned. Multiplying the wedge of every face by $\prod_{i\in I}\lambda_i$, where $I$ is the set of selected positions of the face, defines an isomorphism from $\mathcal{C}_C$ onto the local complex of $C$ in which all functionals are equal to $\chi$. We therefore assume throughout this section that $\chi_i=\chi$ for every $i\in\mathbb{Z}_n$. Each $D_i$ is a copy of $D_F$, and for a vector $v\in D_F$ we write $v_i$ for its copy in $D_i$. We write $x(p)=\chi(p)$ for a palette $p$, and put
\[
  X_a=\chi(e_a)\quad(a=1,2,3),\qquad
  \sigma=\chi(u)=X_1+X_2+X_3,\qquad K=\ker \chi\subseteq D_F.
\]
Since all positions are full, $x(p)\ne 0$ for all six palettes $p$. In particular $X_1,X_2,X_3$ are nonzero, and they are pairwise distinct because $X_a+X_b=x(ab)$. Moreover $x(p^\star)=x(p)+\sigma$. Let $\Phi\in D_F^\vee$ be the linear form with $\Phi(e_a)=X_a^2$ for $a\in\{1,2,3\}$. Squaring is additive in characteristic~$2$, and every palette is one of the vectors $e_a$ and $e_a+e_b$, so
\[
  \Phi(p)=x(p)^2\qquad\text{for every palette }p.
\]

The complexes $\mathcal{C}_C$ and $X'$ of \Cref{sec:odd} coincide in degrees at most $m+1$. If $H_m(\mathcal{C}_C)\ne0$, then~\eqref{eq:standing} holds with $j=m$, since $W_C=6m+3$. In this case we use the cocycle $\psi$ of degree $m$, the slice forms and the space $V_*$ introduced there, and recall that $\psi$ is nonzero on some kernel product on every placement.
\Needspace{8\baselineskip}
\begin{lemma}\label{lem:common-line}
Let $C$ be an aligned odd cycle of length $n=2m+1\ge 5$ with $\chi_i=\chi$ for all $i$ and with $H_m(\mathcal{C}_C)\ne 0$. Then every class in $V_*$ is represented by a function $\rho$ on the six palettes of the form
\[
  \rho(p)=\beta+\gamma\bigl(\sigma+x(p)\bigr)\qquad\text{with }\beta,\gamma\in F.
\]
Consequently, the restriction to $K$ of every slice form lies in the one-dimensional subspace of $K^\vee$ spanned by $\Phi|_K$.
\end{lemma}

\begin{proof}
Let $[\rho]\in V_*$. By the definition of $V_*$ we can choose the representative $\rho=f/x$ for a linear form $f\in D_F^\vee$. Since $V_*$ is invariant under $\rho\mapsto \rho^\star$, the function $\rho^\star-g/x$ is constant for some linear form $g\in D_F^\vee$, and after adding a multiple of $\chi$ to $g$ we have $\rho^\star=g/x$. Thus $\rho(p)=f(p)/x(p)$ and $\rho(p^\star)=g(p)/x(p)$ for every palette $p$. The second equation for $p^\star$ in place of $p$ reads $\rho(p)=g(p^\star)/x(p^\star)$, and therefore
\[
  f(p)\,x(p^\star)=x(p)\,g(p^\star)\qquad\text{for every palette }p.
\]
Let $\{a,b,c\}=\{1,2,3\}$. For $p=e_a$ we have $p^\star=e_b+e_c$ and $f(e_a)=\rho(e_a)X_a$, so
\[
  g(e_b)+g(e_c)=\rho(e_a)(X_b+X_c).
\]
Because $X_1,X_2,X_3$ are distinct, there are $\alpha,\beta,\gamma\in F$ with $g(e_a)=\alpha+\beta X_a+\gamma X_a^2$ for $a=1,2,3$. In characteristic~$2$,
\[
  g(e_b)+g(e_c)=\beta(X_b+X_c)+\gamma(X_b^2+X_c^2)=(X_b+X_c)\bigl(\beta+\gamma(X_b+X_c)\bigr).
\]
Since $X_b+X_c=x(e_b+e_c)\ne 0$, we obtain $\rho(e_a)=\beta+\gamma(X_b+X_c)=\beta+\gamma(\sigma+X_a)$, and hence
\[
  f(e_a)=\rho(e_a)X_a=(\beta+\gamma\sigma)X_a+\gamma X_a^2\qquad(a=1,2,3).
\]
The linear forms $f$ and $(\beta+\gamma\sigma)\chi+\gamma\Phi$ agree on the basis $e_1,e_2,e_3$, so they are equal. Dividing by $x(p)$ gives $\rho(p)=\beta+\gamma(\sigma+x(p))$ for all six palettes, and restricting to $K$ gives $f|_K=\gamma\Phi|_K$.

Every slice form $f_i$ defines the class $[f_i/x]\in V_*$, so its restriction to $K$ is a multiple of $\Phi|_K$. Finally, $\Phi|_K\ne 0$. Otherwise $\Phi=t\chi$ for some $t\in F$, which means $X_a^2=tX_a$ and $X_a=t$ for $a=1,2,3$, while $X_1,X_2,X_3$ are distinct.
\end{proof}

We use \Cref{lem:common-line} in the following form. Choose $w\in K$ with $\Phi(w)=1$, and let $I=\{i_1,\dots,i_m\}$ be a placement. For vectors $k_1,\dots,k_m\in K$, placed at the positions $i_1,\dots,i_m$, the lemma shows that $\psi(k_1\wedge\cdots\wedge k_m)$ is, as a function of each $k_a$, a multiple of $\Phi(k_a)$. Replacing the vectors by $w$ one at a time, we get
\begin{equation}\label{eq:product}
  \psi(k_1\wedge\cdots\wedge k_m)=h_I\prod_{a=1}^{m}\Phi(k_a),\qquad h_I=\psi(w_{i_1}\wedge\cdots\wedge w_{i_m}).
\end{equation}
Since $\psi$ is nonzero on some kernel product on $I$, we have $h_I\ne 0$.

\begin{proposition}\label{prop:len5}
For an aligned $5$-cycle $C$, we have $H_2(\mathcal{C}_C)=0$, also when $\chi(u)=0$. Hence $\mu(\mathcal{C}_C)\ge 3$.
\end{proposition}

\begin{proof}
By \Cref{prop:odd-local}, $H_0(\mathcal{C}_C)=H_1(\mathcal{C}_C)=0$, so it suffices to prove that $H_2(\mathcal{C}_C)=0$. Suppose that $H_2(\mathcal{C}_C)\ne 0$, and let $\psi$ be a cocycle of degree~$2$ as above. We evaluate $\psi$ on the boundaries of two families of chains of degree~$3$, bring $\psi$ into a normal form by adding a coboundary, and arrive at a polynomial identity that forces the constant in~\eqref{eq:product} to vanish.

For a palette $p$ put $v(p)=p/x(p)\in D_F$, so that $\chi(v(p))=1$ and $\Phi(v(p))=x(p)$, and write $v_i(p)$ for the copy of $v(p)$ in $D_i$. For $i\in\mathbb{Z}_5$ and palettes $p,q$ define
\[
  F_i(p,q)=\psi\bigl(v_i(p)\wedge v_{i+2}(q)\bigr),\qquad
  G_i(p)=\psi\bigl(v_i(p)\wedge v_{i+1}(p^\star)\bigr).
\]
The chain $v_{i-1}(p^\star)\wedge v_i(p)\wedge v_{i+2}(q)$, which consists of a dimer and a singleton, and the chain $v_i(p)\wedge v_{i+1}(p^\star)\wedge v_{i+2}(p)$, which is a triple, belong to $(\mathcal{C}_C)_3$. Each of the three terms of their boundaries has coefficient~$1$. Since $\psi$ vanishes on boundaries,
\begin{align}
  F_i(p,q)+F_{i+2}(q,p^\star)+G_{i-1}(p^\star) &= 0, \label{eq:n5-1}\\
  F_i(p,p)+G_i(p)+G_{i+1}(p^\star) &= 0. \label{eq:n5-2}
\end{align}

By~\eqref{eq:product} for the placement $\{i,i+2\}$, the restriction of $\psi$ to $K_i\otimes K_{i+2}$ equals $h_i\,\Phi|_K\otimes\Phi|_K$ with a scalar $h_i\ne 0$. A bilinear form on $D_i\otimes D_{i+2}$ that vanishes on $K_i\otimes K_{i+2}$ has the form $\beta_i\otimes \chi+\chi\otimes\gamma_i$ with linear forms $\beta_i,\gamma_i\in D_F^\vee$. Applying this to the difference of $\psi$ and $h_i\,\Phi\otimes\Phi$ and evaluating at $v_i(p)\wedge v_{i+2}(q)$, we obtain
\[
  F_i(p,q)=b_i(p)+c_i(q)+h_i\,x(p)x(q),
\]
where $b_i(p)=\beta_i(v(p))$ and $c_i(q)=\gamma_i(v(q))$. We substitute this into~\eqref{eq:n5-1} and use $x(p^\star)=x(p)+\sigma$:
\begin{align*}
  (h_i+h_{i+2})\,x(p)x(q)
  &+\bigl(c_i(q)+b_{i+2}(q)+h_{i+2}\sigma x(q)\bigr)\\
  &+\bigl(b_i(p)+c_{i+2}(p^\star)+G_{i-1}(p^\star)\bigr)=0.
\end{align*}
The second bracket depends only on $q$ and the third only on $p$. Take palettes $p,p'$ with $x(p)\ne x(p')$ and $q,q'$ with $x(q)\ne x(q')$, and add the four equations for the pairs $(p,q)$, $(p,q')$, $(p',q)$, $(p',q')$. The result is $(h_i+h_{i+2})(x(p)+x(p'))(x(q)+x(q'))=0$, so $h_i=h_{i+2}$ for all $i\in\mathbb{Z}_5$. As $5$ is odd, all $h_i$ are equal to one scalar $h\ne 0$. The remaining equation now shows that the second bracket is a constant $k_i\in F$, that is,
\[
  c_i(q)=b_{i+2}(q)+h\sigma x(q)+k_i\qquad\text{for every palette }q.
\]

Let $\theta$ be the linear form on $(\mathcal{C}_C)_1=\bigoplus_iD_i$ that equals $\beta_i$ on $D_i$, so that $\theta(v_i(p))=b_i(p)$. The cocycle $\psi'=\psi+\theta\circ\partial$ induces the same linear form on $H_2(\mathcal{C}_C)$ as $\psi$. Let $F'_i$ and $G'_i$ be the functions defined by $\psi'$ in place of $\psi$. They satisfy~\eqref{eq:n5-1} and~\eqref{eq:n5-2}, and
\[
  F'_i(p,q)=F_i(p,q)+b_i(p)+b_{i+2}(q)=k_i+h\bigl(x(p)+\sigma\bigr)x(q).
\]
Solving~\eqref{eq:n5-1} for $G'_{i-1}(p^\star)$ gives
\begin{align*}
  G'_{i-1}(p^\star)
  &= k_i+h\bigl(x(p)+\sigma\bigr)x(q)+k_{i+2}+h\bigl(x(q)+\sigma\bigr)\bigl(x(p)+\sigma\bigr)\\
  &= k_i+k_{i+2}+h\sigma\,x(p^\star),
\end{align*}
and hence $G'_i(p)=k_{i+1}+k_{i+3}+h\sigma x(p)$ for all $i$ and $p$. Substituting $F'_i$ and $G'_i$ into~\eqref{eq:n5-2}, we find
\[
  \sum_{j\in\mathbb{Z}_5}k_j+h\bigl(x(p)^2+\sigma x(p)+\sigma^2\bigr)=0\qquad\text{for every palette }p.
\]
For $p=e_1,e_2,e_3$ this says that the polynomial $ht^2+h\sigma t+h\sigma^2+\sum_jk_j$ of degree at most~$2$ has the three distinct roots $X_1,X_2,X_3$. So it is the zero polynomial and $h=0$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:len7}
For an aligned $7$-cycle $C$, if $H_3(\mathcal{C}_C)\ne 0$, then $\chi(u)=0$.
\end{proposition}

\begin{proof}
Suppose that $H_3(\mathcal{C}_C)\ne 0$ and $\sigma=\chi(u)\ne 0$, and let $\psi$ be a cocycle of degree~$3$ as above. We construct seven cycles $Z_i$ of degree~$3$ on which $\psi$ is nonzero, show that they are homologous to one another, and exhibit a chain whose boundary is their sum. Since $7$ is odd, this is a contradiction.

Fix a palette $p$ and put $p_0=p$ and $p_1=p^\star$. For $i\in\mathbb{Z}_7$ and $a\in\F$ let $v_i(a)$ be the copy of $p_a/x(p_a)$ in $D_i$, so that $\chi(v_i(a))=1$. Define
\[
  z_i=v_i(0)+v_i(1)\in K_i,\qquad Z_i=z_i\wedge z_{i+2}\wedge z_{i+4},
\]
and, for the dimer $\{i,i+1\}$,
\[
  A_i(a)=v_i(a)\wedge v_{i+1}(1+a),\qquad A_i=A_i(0)+A_i(1).
\]
Then $\partial z_i=0$ and $\partial A_i=z_i+z_{i+1}$. Moreover,
\[
  \Phi(z_i)=\frac{\Phi(p)}{x(p)}+\frac{\Phi(p^\star)}{x(p^\star)}=x(p)+x(p^\star)=\sigma.
\]
By~\eqref{eq:product} for the placement $\{i,i+2,i+4\}$, the value $\psi(Z_i)$ is a nonzero multiple of $\sigma^3$, so $\psi(Z_i)\ne 0$.

For every $i\in\mathbb{Z}_7$ the chain $A_i\wedge z_{i+3}\wedge z_{i+5}$ belongs to $(\mathcal{C}_C)_4$, and
\[
  \partial(A_i\wedge z_{i+3}\wedge z_{i+5})=(z_i+z_{i+1})\wedge z_{i+3}\wedge z_{i+5}=Z_{i+3}+Z_{i+1}.
\]
Thus $Z_j$ and $Z_{j+2}$ are homologous for every $j$, and since $7$ is odd, all seven cycles $Z_i$ represent one class $\zeta\in H_3(\mathcal{C}_C)$, with $\psi(\zeta)\ne0$.

Now consider the chain
\[
  Y=\sum_{i\in\mathbb{Z}_7}\biggl(A_i\wedge A_{i+3}+\sum_{\substack{a,b,c\in\F\\ a+b+c=1}}A_i(a)\wedge v_{i+3}(b)\wedge v_{i+5}(c)\biggr)\in(\mathcal{C}_C)_4,
\]
whose faces have four selected positions and no triple. We compute $\partial Y$ in three parts.

First, $\partial(A_i\wedge A_{i+3})=(z_i+z_{i+1})\wedge A_{i+3}+A_i\wedge(z_{i+3}+z_{i+4})$. With $j=i+3$ the first term is $A_j\wedge(z_{j+4}+z_{j+5})$. In the sum over $i\in\mathbb{Z}_7$ the terms $A_i\wedge z_{i+4}$ occur twice and cancel, and
\[
  \partial\Bigl(\sum_{i}A_i\wedge A_{i+3}\Bigr)=\sum_{i}A_i\wedge(z_{i+3}+z_{i+5}).
\]

Second, consider the terms of the boundary of the triple sum in which a singleton is deleted. Deleting $v_{i+5}(c)$ leaves $A_i(a)\wedge v_{i+3}(b)$, and each pair $(a,b)\in\F^2$ occurs for exactly one $c$, so these terms add up to $A_i\wedge z_{i+3}$. In the same way, deleting $v_{i+3}(b)$ gives $A_i\wedge z_{i+5}$. Summed over $i$, these terms cancel the boundary computed in the first part.

Third, consider the terms in which a position of the dimer $A_i(a)=v_i(a)\wedge v_{i+1}(1+a)$ is deleted. They are wedges $v_j(a')\wedge v_{j+2}(b')\wedge v_{j+4}(c')$ with $j\in\mathbb{Z}_7$ and $a',b',c'\in\F$. Deleting $v_i(a)$ gives such a wedge with $j=i+1$ and $(a',b',c')=(1+a,b,c)$, and the condition $a+b+c=1$ becomes $a'+b'+c'=0$. Deleting $v_{i+1}(1+a)$ gives such a wedge with $j=i+3$ and $(a',b',c')=(b,c,a)$, and the condition becomes $a'+b'+c'=1$. Hence every wedge $v_j(a')\wedge v_{j+2}(b')\wedge v_{j+4}(c')$ occurs exactly once, and these terms add up to $\sum_jz_j\wedge z_{j+2}\wedge z_{j+4}$.

Altogether $\partial Y=\sum_{i\in\mathbb{Z}_7}Z_i$. In characteristic~$2$ this gives $\zeta=7\zeta=0$ in $H_3(\mathcal{C}_C)$, which contradicts $\psi(\zeta)\ne 0$.
\end{proof}

\section{Six spanning trees and a basis face}\label{sec:global}

We return to the space $D$ over $\F$ of \Cref{sec:switches} and prove that $Q$ has a basis face. The allowed faces of all components of $\Gamma$ together span a complex whose differential depends linearly on $r=\dim_{\F}Q$ parameters. \Cref{lem:poly-exact} is a general statement about complexes over a polynomial ring: exactness in low degrees can be tested after substituting elements of extension fields for the variables, provided that the range of exact degrees grows with the transcendence degree of the field generated by these elements. \Cref{lem:trdeg} verifies this hypothesis for the complex of allowed faces. Its proof combines the local bounds of \Cref{sec:paths-even,sec:odd,sec:small-odd} with the six trees. A basis face is then obtained from a nonzero cochain of degree $r$.

\subsection{Exactness over a polynomial ring}

Let $\mathbb{K}$ be a field and let
\[
  \mathcal{E}^0\xrightarrow{\;\delta\;}\mathcal{E}^1\xrightarrow{\;\delta\;}\mathcal{E}^2\xrightarrow{\;\delta\;}\cdots
\]
be a cochain complex $\mathcal{E}$ of finite free modules over the polynomial ring $\mathbb{K}[x_1,\dots,x_n]$; we put $\mathcal{E}^j=0$ for $j<0$. In chosen bases, $\delta$ is given by matrices with polynomial entries. For an extension field $F$ of $\mathbb{K}$ and a point $a=(a_1,\dots,a_n)\in F^n$, substituting $x_k=a_k$ in these matrices gives a cochain complex $\mathcal{E}(a)$ of finite-dimensional vector spaces over $F$, the \emph{specialisation} of $\mathcal{E}$ at $a$. We write $\mathbb{K}(a)$ for the subfield of $F$ generated over $\mathbb{K}$ by $a_1,\dots,a_n$.

\begin{lemma}\label{lem:poly-exact}
Let $s$ be an integer. Suppose that for every extension field $F$ of $\mathbb{K}$ and every point $a\in F^n$,
\[
  H^j\bigl(\mathcal{E}(a)\bigr)=0\qquad\text{for all }j<s+\trdeg_{\mathbb{K}} \mathbb{K}(a).
\]
Then $H^j(\mathcal{E})=0$ for all $j<s+n$.
\end{lemma}

\begin{proof}
We use induction on $n$; the statement for $n$ variables is understood for all fields $\mathbb{K}$, all complexes $\mathcal{E}$ and all integers $s$. For $n=0$ the complex $\mathcal{E}$ is its own specialisation over $F=\mathbb{K}$, and the hypothesis is the conclusion.

Let $n\ge 1$, fix $j<s+n$, and let $z\in \mathcal{E}^j$ satisfy $\delta z=0$. We show in two steps that $z$ is a coboundary.

\medskip
\emph{Step~1: $fz$ is a coboundary for some nonzero polynomial $f\in \mathbb{K}[x_n]$.} Extending the coefficients from $\mathbb{K}[x_n]$ to the field $\mathbb{K}(x_n)$ turns $\mathcal{E}$ into a complex $\mathcal{E}_1$ of finite free modules over $\mathbb{K}(x_n)[x_1,\dots,x_{n-1}]$. Let $F$ be an extension field of $\mathbb{K}(x_n)$ and let $a'\in F^{n-1}$. Then $\mathcal{E}_1(a')=\mathcal{E}(a',x_n)$, and since $x_n$ is transcendental over $\mathbb{K}$,
\[
  \trdeg_{\mathbb{K}} \mathbb{K}(a',x_n)=1+\trdeg_{\mathbb{K}(x_n)}\mathbb{K}(x_n)(a').
\]
Hence $\mathcal{E}_1$ satisfies the hypothesis of the lemma with $n-1$ variables and with $s+1$ in place of $s$. Since $j<(s+1)+(n-1)$, the induction hypothesis gives $H^j(\mathcal{E}_1)=0$. So $z=\delta y$ for some $y\in \mathcal{E}_1^{j-1}$, and for a common denominator $f\in \mathbb{K}[x_n]$ of the coefficients of $y$ we obtain $fz=\delta w$ with $w=fy\in \mathcal{E}^{j-1}$.

\medskip
\emph{Step~2: if $gz'$ is a coboundary for some $z'\in \mathcal{E}^j$ and some irreducible polynomial $g\in \mathbb{K}[x_n]$, then $z'$ is a coboundary.} Let $gz'=\delta w$ with $w\in \mathcal{E}^{j-1}$. The field $\mathbb{K}'=\mathbb{K}[x_n]/(g)$ is a finite extension of $\mathbb{K}$, and $\mathcal{E}'=\mathcal{E}/g\mathcal{E}$ is a complex of finite free modules over $\mathbb{K}'[x_1,\dots,x_{n-1}]$. Let $\tau\in \mathbb{K}'$ be the class of $x_n$. For an extension field $F$ of $\mathbb{K}'$ and a point $a'\in F^{n-1}$ we have $\mathcal{E}'(a')=\mathcal{E}(a',\tau)$ and $\mathbb{K}(a',\tau)=\mathbb{K}'(a')$. Since $\mathbb{K}'$ is algebraic over $\mathbb{K}$,
\[
  \trdeg_{\mathbb{K}} \mathbb{K}'(a')=\trdeg_{\mathbb{K}'}\mathbb{K}'(a').
\]
Hence $\mathcal{E}'$ satisfies the hypothesis of the lemma with $n-1$ variables and the same $s$. Since $j-1<s+(n-1)$, the induction hypothesis gives $H^{j-1}(\mathcal{E}')=0$. The class $\bar w$ of $w$ in $\mathcal{E}'$ satisfies $\delta\bar w=0$, so it is the coboundary of the class of some $v\in \mathcal{E}^{j-2}$. Thus $w=\delta v+gw'$ with $w'\in \mathcal{E}^{j-1}$, and
\[
  gz'=\delta w=g\,\delta w'.
\]
The module $\mathcal{E}^j$ is free over an integral domain, so $z'=\delta w'$.

\medskip
Write the polynomial $f$ of Step~1 as a nonzero constant times a product $g_1g_2\cdots g_\ell$ of irreducible polynomials. Step~2 applies to $g=g_1$ and $z'=g_2\cdots g_\ell z$, then to $g=g_2$ and $z'=g_3\cdots g_\ell z$, and so on. After $\ell$ applications, $z$ is a coboundary.
\end{proof}

\subsection{The complex of allowed faces}

Fix a basis $q_1,\dots,q_r$ of $Q$. For every position $i\in E(G)$ and every $k\in\{1,\dots,r\}$ let $\chi_i^k:D\to\F$ be the linear functional that gives the $k$th coordinate of a switch column at $i$:
\[
  b_i\otimes y+L=\sum_{k=1}^r\chi_i^k(y)\,q_k\qquad(y\in D).
\]
At a triangular position $i$ we have $b_i\otimes u\in L$, and therefore $\chi_i^k(u)=0$ for all $k$.

In this subsection $D_i$ is a copy of $D$ over $\F$ for each position $i$; its extension $D_i\otimes_{\F}F$ to a field $F$ is the space called $D_i$ in \Cref{sec:paths-even,sec:odd,sec:small-odd}. Let $U$ be the graded $\F$-subspace of $\bigwedge^\bullet\bigl(\bigoplus_{i\in E(G)}D_i\bigr)$ spanned by the wedges $\bigwedge_{i\in I}p_i$ of all allowed faces $\{(i,p_i):i\in I\}$. The empty face gives $U_0=\F$. Since \Cref{def:face} constrains each component of $\Gamma$ separately, $U=\bigotimes_C U_C$, where $U_C$ is the span of the wedges of the allowed faces whose selected positions lie in the component $C$. For $1\le k\le r$ let $\partial_k:U_j\to U_{j-1}$ be the contraction with the functionals $\chi_i^k$,
\[
  \partial_k\Bigl(\bigwedge_{i\in I}p_i\Bigr)=\sum_{i\in I}\chi_i^k(p_i)\bigwedge_{i'\in I\setminus\{i\}}p_{i'}.
\]
It maps $U$ into $U$ because every subset of an allowed face is an allowed face. In $\partial_k\partial_l$, the deletion of the two factors at positions $i\ne i'$ has coefficient $\chi_i^k\chi_{i'}^l+\chi_{i'}^k\chi_i^l$, which is symmetric in $k$ and $l$ and vanishes in characteristic~$2$ for $k=l$. Hence
\begin{equation}\label{eq:commute}
  \partial_k^2=0\qquad\text{and}\qquad\partial_k\partial_l=\partial_l\partial_k\qquad(1\le k,l\le r).
\end{equation}

Let $F$ be a field of characteristic~$2$ and let $a\in F^r$. Let $\lambda_a:Q\to F$ be the $\F$-linear map with $\lambda_a(q_k)=a_k$. On $U_F=U\otimes_{\F}F$, the map $\partial(a)=\sum_{k=1}^r a_k\partial_k$ is the contraction differential of \Cref{sec:paths-even} for the functionals $\chi_i=\sum_{k=1}^r a_k\chi_i^k\in(D_i\otimes_{\F}F)^\vee$, whose values on palettes are
\begin{equation}\label{eq:chi-a}
  \chi_i(p)=\lambda_a(b_i\otimes p+L).
\end{equation}
These functionals satisfy $\chi_i(u)=0$ at the triangular positions. For each component $C$ of $\Gamma$ the space $U_C\otimes_{\F}F$ is the local chain space $\mathcal{C}_C$, and the contraction with a functional is a derivation of the exterior algebra. Therefore $(U_F,\partial(a))$ is the tensor product over $F$ of the local complexes $\mathcal{C}_C$ of the components $C$ of $\Gamma$.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:trdeg}
Let $F$ be a field of characteristic~$2$ and let $a\in F^r$. Then
\[
  H_j\bigl(U_F,\partial(a)\bigr)=0\qquad\text{for all }j<\trdeg_{\F}\F(a).
\]
\end{lemma}

\begin{proof}
Take the functionals $\chi_i$ of~\eqref{eq:chi-a}, compute the weights $w_i$ and their sums $W_C$ for them, and write $\mu_C=\mu(\mathcal{C}_C)$ for each component $C$ of $\Gamma$. By the K\"unneth formula, $\mu(U_F,\partial(a))=\sum_C\mu_C$, so it suffices to prove that
\[
  \trdeg_{\F}\F(a)\le\sum_C\mu_C.
\]
If some $\mu_C$ is infinite, there is nothing to prove, so let every $\mu_C$ be finite. The proof compares, for each of the six trees and each component, the transcendence degree of a subfield of $\F(a)$ with the local bounds.

Fix one of the six trees $T_t$. The classes $b_i\otimes p+L$ with $i\in E(T_t)$ and $p$ a palette span $Q$, so by~\eqref{eq:chi-a} the values $\chi_i(p)$ with $i\in E(T_t)$ span $\lambda_a(Q)$ over $\F$, and $\lambda_a(Q)$ contains $a_1,\dots,a_r$. These values therefore generate the field $\F(a)$. For each component $C$ let $K_{t,C}\subseteq\F(a)$ be the subfield generated over $\F$ by the values $\chi_i(p)$ with $i\in E(T_t)\cap V(C)$, and put $k_{t,C}=|E(T_t)\cap V(C)|$. The subfields $K_{t,C}$ together generate $\F(a)$, and hence
\begin{equation}\label{eq:tree-sum}
  \trdeg_{\F}\F(a)\le\sum_C\trdeg_{\F}K_{t,C}\qquad(1\le t\le 6).
\end{equation}
We claim that every component $C$ of $\Gamma$ satisfies
\begin{equation}\label{eq:six-tree-charge}
  \sum_{t=1}^6\trdeg_{\F}K_{t,C}\le 6\mu_C.
\end{equation}
Summing~\eqref{eq:tree-sum} over the six trees and applying~\eqref{eq:six-tree-charge} then gives $6\trdeg_{\F}\F(a)\le 6\sum_C\mu_C$, as required.

By \Cref{lem:tri-local}, \Cref{prop:paths} and \Cref{prop:even-cycles}, every triangle component, path and even cycle satisfies $6\mu_C\ge W_C$; for paths we use that $\tilde{w}_i\ge w_i$. By \Cref{prop:odd-local}, so does every odd cycle of length $n=2m+1\ge 5$, unless the cycle is aligned and $\mu_C=m$, and by \Cref{prop:len5} this exception does not occur for $n=5$. This leaves three cases.

\medskip
\emph{Case~1: $6\mu_C\ge W_C$.} At a position $i\in E(T_t)\cap V(C)$, the $\F$-linear map $D\to F$, $y\mapsto\chi_i(y)$, vanishes on every palette $p$ with $\chi_i(p)=0$, and also on $u$ if $C$ is a triangle component. By the definition of the weights, its image has dimension at most $w_i$ over $\F$. The field $K_{t,C}$ is generated by these images, so $\trdeg_{\F}K_{t,C}\le\sum_{i\in E(T_t)\cap V(C)}w_i$. The six trees are pairwise edge-disjoint, and therefore
\[
  \sum_{t=1}^6\trdeg_{\F}K_{t,C}\le\sum_{i\in V(C)}w_i=W_C\le 6\mu_C.
\]

\emph{Case~2: $C$ is an aligned odd cycle of length $n=2m+1\ge 9$ and $\mu_C=m$.} Write $\chi_i=\lambda_i\chi$ with $\lambda_i\in F^\times$, where $\chi$ is scaled so that $\chi(e_1)=1$. Every value $\chi_i(p)$ is then a product of $\lambda_i$ and a sum of some of the elements $1$, $\chi(e_2)$, $\chi(e_3)$. Hence $K_{t,C}$ lies in the field generated over $\F$ by $\chi(e_2)$, $\chi(e_3)$ and the $k_{t,C}$ scalars $\lambda_i$ with $i\in E(T_t)\cap V(C)$, so $\trdeg_{\F}K_{t,C}\le k_{t,C}+2$. Since $\sum_{t=1}^6k_{t,C}\le n$ and $n\ge 9$,
\[
  \sum_{t=1}^6\trdeg_{\F}K_{t,C}\le n+12\le 3n-3=6m=6\mu_C.
\]

\emph{Case~3: $C$ is an aligned cycle of length $7$ and $\mu_C=3$.} By \Cref{prop:len7}, $\chi(u)=\chi(e_1)+\chi(e_2)+\chi(e_3)=0$. With $\chi(e_1)=1$ this gives $\chi(e_3)=1+\chi(e_2)$, so the scalar $\chi(e_3)$ can be omitted from the generators in Case~2, and $\trdeg_{\F}K_{t,C}\le k_{t,C}+1$. Therefore
\[
  \sum_{t=1}^6\trdeg_{\F}K_{t,C}\le 7+6=13\le 18=6\mu_C.
\]
This proves~\eqref{eq:six-tree-charge} in all three cases, and the lemma follows.
\end{proof}

\subsection{Extraction of a basis face}

Let $R=\F[x_1,\dots,x_r]$. Write $U_j^*=\Hom_{\F}(U_j,\F)$, and let $\delta_k:U_{j-1}^*\to U_j^*$ be the transpose of $\partial_k$. By~\eqref{eq:commute} the maps $\delta_k$ square to zero and commute with one another. Hence the free $R$-modules $\mathcal{E}^j=R\otimes_{\F}U_j^*$ with the $R$-linear map
\[
  \delta=\sum_{k=1}^r x_k\delta_k
\]
form a cochain complex $\mathcal{E}$. For a field $F$ of characteristic~$2$ and a point $a\in F^r$, the specialisation $\mathcal{E}(a)$ is the dual over $F$ of the complex $(U_F,\partial(a))$. So $H^j(\mathcal{E}(a))$ is the dual space of $H_j(U_F,\partial(a))$, and it vanishes for all $j<\trdeg_{\F}\F(a)$ by \Cref{lem:trdeg}. \Cref{lem:poly-exact} with $\mathbb{K}=\F$, $n=r$ and $s=0$ now gives
\begin{equation}\label{eq:exact}
  H^j(\mathcal{E})=0\qquad\text{for all }j<r.
\end{equation}

\begin{proof}[Proof of \Cref{thm:main}]
Let $\omega\in U_0^*$ be the functional with $\omega(1)=1$. For a subset $J\subseteq\{1,\dots,r\}$ put
\[
  \omega_J=\Bigl(\prod_{k\in J}\delta_k\Bigr)\omega\in U_{|J|}^*,
\]
and regard $\omega_J$ as the element $1\otimes\omega_J$ of $\mathcal{E}^{|J|}$. Since $\delta_k\omega_J=0$ for $k\in J$, we have
\begin{equation}\label{eq:delta-omega}
  \delta\omega_J=\sum_{k\notin J}x_k\,\omega_{J\cup\{k\}}.
\end{equation}

We claim that $\omega_{\{1,\dots,r\}}\ne 0$. Suppose that it vanishes. We show by downward induction on $|J|$ that $\omega_J=0$ for every $J$. Let $|J|<r$ and assume that $\omega_{J'}=0$ for all $J'$ with $|J'|=|J|+1$. Then $\delta\omega_J=0$ by~\eqref{eq:delta-omega}, and by~\eqref{eq:exact} there is $y\in\mathcal{E}^{|J|-1}$ with $\omega_J=\delta y$. The coordinates of $\delta y$ lie in the ideal $(x_1,\dots,x_r)$ of $R$, while the coordinates of $\omega_J$ are constants. Hence $\omega_J=0$. For $J=\emptyset$ we obtain $\omega=0$, a contradiction.

Now let $\{(i,p_i):i\in I\}$ be an allowed face with $|I|=r$. Then
\[
  \omega_{\{1,\dots,r\}}\Bigl(\bigwedge_{i\in I}p_i\Bigr)
  =\omega\Bigl(\partial_1\partial_2\cdots\partial_r\bigwedge_{i\in I}p_i\Bigr)
  =\sum_{\pi}\prod_{k=1}^r\chi_{\pi(k)}^k\bigl(p_{\pi(k)}\bigr),
\]
where $\pi$ runs over the bijections from $\{1,\dots,r\}$ to $I$. In characteristic~$2$ this sum is the determinant of the $r\times r$ matrix whose column for $i\in I$ consists of the coordinates $\chi_i^1(p_i),\dots,\chi_i^r(p_i)$ of the class $b_i\otimes p_i+L$ in the basis $q_1,\dots,q_r$. The wedges of the allowed faces with $r$ selected positions span $U_r$, and $\omega_{\{1,\dots,r\}}\ne 0$. So this determinant is nonzero for some allowed face, which is then a basis face, and \Cref{thm:main} follows from \Cref{prop:reduction}.
\end{proof}

\begin{proof}[Proof of \Cref{cor:12ec}]
Decompose each of the at most four even subgraphs of \Cref{thm:main} into pairwise edge-disjoint circuits. The two edges of a transition of $T$ lie in different parts, hence in different circuits. For the last assertion, take any circuit decomposition of $G$ and let $T$ be the $2$-transition system formed by its transitions. A circuit decomposition compatible with $T$ has no transition in common with the first one. If $G$ has an edge, then the first decomposition has a transition, and so the two are distinct.

It remains to treat the hypothesis on edge-connectivity. In an $11$-edge-connected Eulerian multigraph every edge cut has even size, hence size at least~$12$. For a partition of $V(G)$ into $s\ge 2$ nonempty parts, summing the sizes of the cuts around the parts and dividing by~$2$ shows that at least $6s$ edges join different parts. The theorem of Nash-Williams and Tutte \citep{NW61,Tut61} then provides six pairwise edge-disjoint spanning trees.
\end{proof}

\begin{proof}[Proof of \Cref{cor:loops}]
Delete all loops of $G$ and discard the prescribed pairs that contain an incidence of a loop. The six spanning trees contain no loop, so they are spanning trees of the resulting loopless Eulerian multigraph $G'$. \Cref{thm:main} gives a partition of $E(G')$ into four even subgraphs, some of which may be empty, that is compatible with the remaining pairs. We now add the loops to these parts one at a time. A loop changes no degree parity, and its two incidences lie in at most two prescribed pairs, so at most two edges are paired with it. We put the loop into a part that contains neither of these edges. The resulting partition of $E(G)$ is compatible with $T$. For the circuit decomposition, take every loop as a circuit and decompose the remaining edges of each part into circuits.
\end{proof}

\Needspace{10\baselineskip}
\begingroup
\raggedright
\setlength{\bibsep}{2pt}

\endgroup


\begin{thebibliography}{10}

\bibitem[DeV]{DeV}%
Matt DeVos.
\href{https://www.sfu.ca/~mdevos/papers/sbase.pdf}{\emph{Stable bases and circuit decompositions}}.
Undated manuscript.

\bibitem[FZ00]{FZ00}%
Genghua Fan and Cun-Quan Zhang.
\href{https://doi.org/10.1006/jctb.1999.1923}{\emph{Circuit decompositions of Eulerian graphs}}.
J. Combin. Theory Ser. B \textbf{78}(1) (2000), 1--23.

\bibitem[Fle80]{Fle80}%
Herbert Fleischner.
\href{https://doi.org/10.1016/0095-8956(80)90077-5}{\emph{Eulersche Linien und Kreis\"uberdeckungen, die vorgegebene Durchg\"ange in den Kanten vermeiden}}.
J. Combin. Theory Ser. B \textbf{29}(2) (1980), 145--167.

\bibitem[FBZZ19]{FBZZ19}%
Herbert Fleischner, Behrooz Bagheri Gh., Cun-Quan Zhang and Zhang Zhang.
\href{https://doi.org/10.1016/j.jctb.2018.11.008}{\emph{Cycle covers (III)---Compatible circuit decomposition and $K_5$-transition minor}}.
J. Combin. Theory Ser. B \textbf{137} (2019), 25--54.

\bibitem[FGJ07]{FGJ07}%
Herbert Fleischner, Fran\c{c}ois Genest and Bill Jackson.
\href{https://doi.org/10.1002/jgt.20262}{\emph{Compatible circuit decompositions of 4-regular graphs}}.
J. Graph Theory \textbf{56}(3) (2007), 227--240.

\bibitem[Jac93]{Jac93}%
Bill Jackson.
\href{https://doi.org/10.1017/CBO9780511662089.008}{\emph{On circuit covers, circuit decompositions and Euler tours of graphs}}.
In \emph{Surveys in Combinatorics, 1993}, London Math. Soc. Lecture Note Ser. \textbf{187}, Cambridge Univ. Press, 1993, 191--210.

\bibitem[NW61]{NW61}%
C.~St.~J.~A. Nash-Williams.
\href{https://doi.org/10.1112/jlms/s1-36.1.445}{\emph{Edge-disjoint spanning trees of finite graphs}}.
J. London Math. Soc. \textbf{s1-36}(1) (1961), 445--450.

\bibitem[OAI26]{OAI26}%
OpenAI.
\href{https://cdn.openai.com/pdf/04d1d1e4-bc75-476a-97cf-49055cd98d31/cdc_proof.pdf}{%
  \emph{A proof of the cycle double cover conjecture}}.
2026.

\bibitem[Oum26]{Oum26}%
Sang-il Oum.
\href{https://arxiv.org/abs/2607.16356}{%
  \emph{A proof of the cycle double cover conjecture by OpenAI: An exposition}}.
Preprint arXiv:2607.16356v3 (2026).

\bibitem[Tut61]{Tut61}%
W.~T. Tutte.
\href{https://doi.org/10.1112/jlms/s1-36.1.221}{\emph{On the problem of decomposing a graph into $n$ connected factors}}.
J. London Math. Soc. \textbf{s1-36}(1) (1961), 221--230.

\bibitem[Uly26]{Uly26}%
N.~Ulyanov.
\href{https://arxiv.org/abs/2607.13225}{\emph{Graph Puzzles III.1: A proof of Sabidussi's compatibility conjecture with 4 colours}}.
arXiv:2607.13225 (2026).

\bibitem[Zha12]{Zha12}%
Cun-Quan Zhang.
\href{https://doi.org/10.1017/CBO9780511863158}{\emph{Circuit Double Cover of Graphs}}.
London Math. Soc. Lecture Note Ser. \textbf{399}, Cambridge Univ. Press, 2012.

\end{thebibliography}
\end{document}